\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\tikzset{
  quiver/.style={baseline=(current bounding box.center),
    every node/.style={font=\small},line width=.48pt,
    >={Stealth[length=4.5pt,width=3.6pt]}},
  qarrow/.style={decoration={markings,
    mark=at position .57 with {\arrow{Stealth[length=4.8pt,width=3.85pt]}}},
    postaction={decorate}},
  vertex/.style={circle,draw=black!70,fill=white,inner sep=.65pt,
    outer sep=.65pt,minimum size=12.5pt,line width=.36pt},
  arrowlabel/.style={inner sep=1.7pt,font=\footnotesize},
  framing/.style={rectangle,draw=black!70,fill=white,inner sep=1.3pt,
    outer sep=.65pt,minimum size=13pt,line width=.36pt}}
\newcommand{\qdouble}[2]{%
  \draw[qarrow] (#1) to[bend left=10] (#2);
  \draw[qarrow] (#1) to[bend right=10] (#2);}
\newcommand{\qtriple}[2]{%
  \draw[qarrow] (#1) to[bend left=17] (#2);
  \draw[qarrow] (#1) -- (#2);
  \draw[qarrow] (#1) to[bend right=17] (#2);}
\newcommand{\qtriangle}{%
  \node[vertex] (1) at (0,1.43) {$1$};
  \node[vertex] (2) at (-1.32,-.82) {$2$};
  \node[vertex] (3) at (1.32,-.82) {$3$};}
\newcommand{\qcycle}{%
  \draw[qarrow] (1) -- (2);
  \draw[qarrow] (2) -- (3);
  \draw[qarrow] (3) -- (1);}
\usepackage{hyperref}
\usepackage{xcolor}
\hypersetup{colorlinks, linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black}}

\hypersetup{pdftitle={Quantum Positivity of Global Cluster Bases},pdfauthor={JiaRui Fei}}
\numberwithin{equation}{section}

\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cU}{\mathcal U}
\newcommand{\cI}{\mathcal I}
\newcommand{\cK}{\mathcal K}
\newcommand{\cF}{\mathcal F}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\pH}{{}^{p}\!H}
\newcommand{\framing}{\mathsf w}
\newcommand{\Hyp}{\mathsf H}
\newcommand{\cyc}{\mathsf V}
\newcommand{\ev}{\mathsf m}
\newcommand{\tpose}{\mathsf T}
\newcommand{\extp}{\boxtimes}
\newcommand{\nil}{\mathrm{nil}}
\newcommand{\ssq}{\mathbin{/\mkern-5mu/}}

\begin{document}
\raggedbottom

\title{Quantum Positivity of Global Cluster Bases}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No.~12571038).}

\date{}


\begin{abstract}
We prove quantum positivity of the structure constants of the global cluster basis for every skew-symmetric seed admitting a reddening sequence. For a Jacobi-finite algebraic potential we construct a bar-invariant basis of a subalgebra of the quantum upper cluster algebra. This is the global cluster basis whenever a reddening sequence is admissible for the potential. A single basis element of nonpositive mutable degree determines the basis if the full subquiver on the zero coordinates has a reddening sequence admissible for the restricted potential. We compute the graded Laurent coefficients by cup product with an Euler class. On acyclic support we describe them by monodromy invariants on quiver Grassmannians and determine their nonzero degrees by Euler form inequalities. For skew-symmetrizable seeds admitting a reddening sequence, positivity of all structure constants forces the symmetrizer entries in each component to form a divisibility chain.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

We prove that the global cluster basis has quantum positive
structure constants for every skew-symmetric seed admitting a
reddening sequence (Theorem~\ref{thm:main}). Our proof realizes multiplication by a direct sum
decomposition of complexes. After separating the summands
indexed by larger degrees in the dominance order, we recover
the normalized structure constant from the vanishing cycles of
the remaining summand.

A mutation sequence is \emph{reddening} if all final $c$-vectors
for principal coefficients are nonpositive. For a skew-symmetrizable
quantum seed admitting such a sequence, Fei and Liu
\cite[Theorem~1.1]{FL} construct a common crystal lattice.
The residue basis is indexed by \emph{tropical points}, the integral
degrees in the various seeds identified by tropical mutation. The unique integral bar-invariant lifts of these basis vectors form the \emph{global
cluster basis} $\cL$ of the quantum upper cluster algebra $\cU$
with frozen variables inverted. By
\cite[Theorem~2.8]{FL} this is Qin's \emph{common triangular basis}
\cite[Definition~6.1.3]{QinTri}. The triangular basis for acyclic
seeds goes back to Berenstein and Zelevinsky \cite[Theorem~1.4]{BZTri}.

Davison \cite{Dav} proved quantum Laurent positivity for cluster
monomials. Davison and Mandel \cite{DM} proved strong positivity for
the quantum theta basis. For many cluster algebras arising from
symmetric Cartan data, Qin proved positivity of the common triangular
basis via monoidal categories \cite[Theorem~1.1 and Remark~1.3]{QinLie}.
Tang \cite[Theorem~3.1]{Tang3} constructed a strongly positive basis
for mutation-acyclic skew-symmetrizable quantum cluster algebras.
The choice of basis matters beyond the skew-symmetric case.
In rank two with exchange parameters $(2,3)$, Tang
\cite[Theorem~1.3]{Tang} found a negative coefficient in a
structure constant of the triangular basis.

Fix a quantum seed $t$ with $m$ vertices, the first $n$ mutable.
Write $E$ for its exchange matrix in the row convention of
\cite{FL} and $B$ for its mutable part. Assume that $B$ is skew-symmetric.
The compatible integral skew form $\Lambda$ satisfies
$E\Lambda=-(D\mid 0)$ with $D=\operatorname{diag}(\kappa_i)$
positive integral \cite{BZ}. We first take $D=I_n$.
Let $v$ be an indeterminate, $u=v^{-1}$, $R=\Z[v^{\pm1}]$
and $\N=\{0,1,\ldots\}$. A Laurent polynomial is \emph{quantum
positive} if it belongs to $\N[v^{\pm1}]$.

Write $X_t^p$ for the based monomial of exponent $p\in\Z^m$.
For row vectors $p,q$ with mutable parts $g,g'$, write
$\Lambda(p,q)=p\Lambda q^{\tpose}$, where $\tpose$ denotes
transpose. When $t$ admits a reddening sequence, let $L_p\in\cL$
have leading term $X_t^p$. We call $d$ the \emph{displacement}
of the term of exponent $p-dE$. Write $l_g(d;v)$ for its coefficient
and $N_{g,g'}(c)$ for the \emph{normalized structure constants},
so that
\begin{align*}
 L_p&=\sum_{d\in\N^n}l_g(d;v)X_t^{p-dE},\qquad l_g(0;v)=1,\\
 v^{-\Lambda(p,q)}L_p L_q&=\sum_{c\in\N^n}N_{g,g'}(c)L_{p+q-cE}.
\end{align*}

\smallskip\noindent\emph{From Laurent coefficients to complexes.}
We lift the comparison of coefficients in the second identity
to a direct sum decomposition. Let $Q$ be the quiver with
$\max(0,-B_{ij})$ arrows from $i$ to $j$.
Its Euler form is $\chi(a,b)=a\cdot b-\sum_{i\to j}a_i b_j$,
where $a\cdot b=\sum_i a_i b_i$ and we count arrows with multiplicity.

Choose $f,h\in\N^n$ with $f-h=g$. The moduli space $X_{h,d}$
parametrizes representations of dimension $d$ with maps $J_i$
from the vertex spaces to $\C^{h_i}$ such that $\bigoplus_i\ker J_i$
contains no nonzero subrepresentation. The map $X_{h,d}\to U_d$
forgets the framing and takes the semisimplification, where $U_d$
parametrizes semisimple representations of dimension $d$ up to
isomorphism. Let $\mathcal V_i$ be the tautological bundle at $i$
and $e_f$ the Euler class of $\bigoplus_i\mathcal V_i^{\oplus f_i}$.
The image of cup product by $e_f$ on perverse cohomology over
$U_d$ defines a semisimple complex $\mathbf K_g(d)$, independent
of the choice of $f,h$ up to isomorphism (Proposition~\ref{prop:stable}).
Write $\odot$ for direct image of the external product under
direct sum of representations. The shift
$k(a,b)=g\cdot b-g'\cdot a-aBb^{\tpose}$ accounts for the power
of $u$ in the normalized product of monomials.

\begin{mainthm}[Geometric multiplication]\label{thm:productIntro}
For every finite quiver without loops or two-cycles, splitting the
framing gives semisimple complexes $\mathbf N_{g,g'}(c)$ on $U_c$
such that
\[ \bigoplus_{a+b=d}\bigl(\mathbf K_g(a)\odot\mathbf K_{g'}(b)\bigr)[k(a,b)]\simeq \bigoplus_{c+e=d}\mathbf N_{g,g'}(c)\odot\mathbf K_{g+g'-cB}(e). \]
Their isomorphism classes are independent of the auxiliary framings.
They satisfy the associativity identity of Corollary~\ref{cor:assoc},
and Verdier duality exchanges $g$ and $g'$.
\end{mainthm}

Since $\mathbf K_x(0)=\Q$ on a point for every $x$, the term
$c=d$ on the right is precisely $\mathbf N_{g,g'}(d)$. We
construct this summand by hyperbolic restriction of an intersection
complex in \eqref{eq:ncomplex}.

\smallskip\noindent\emph{From complexes to Laurent polynomials.} An \emph{algebraic
potential} $W$ on $Q$ is a finite linear combination of oriented
cycles modulo cyclic permutation. It is \emph{Jacobi-finite} if its
completed Jacobian algebra is finite dimensional. A mutation is
\emph{admissible} if no two-cycles remain after reduction
(\S\ref{sec:mutation}).
A sequence is admissible for $W$ if each successive mutation
is admissible. We call $W$ \emph{nondegenerate} if this holds
for every sequence.
For a complex $K$ on $U_d$ let $\ev_d^W(K)$ denote the graded
dimension at the origin of its shifted vanishing cycles for
the trace of $W$ (\S\ref{sec:cycles}). For Jacobi-finite $W$ set
\[ L_{p,t}^W=\sum_{d\in\N^n}\ev_d^W(\mathbf K_g(d)) X_t^{p-dE}. \]

\begin{mainthm}[Mutation and reconstruction]\label{thm:mutIntro}
For any Jacobi-finite algebraic potential $W$, the $L_{p,t}^W$
are Laurent polynomials and form a bar-invariant basis of an
$R$-subalgebra $\cU^W\subseteq\cU$ with quantum positive structure
constants.

For each admissible mutation $t\mapsto t'$ let $p'$ be the
tropical mutation of $p$ and $W'$ any algebraic representative of
the mutated potential. In the common skew field we have
$L_{p,t}^W=L_{p',t'}^{W'}$ for every $p$. If $W$ is nondegenerate, the basis
is Laurent positive in every seed and contains all based monomials
with nonnegative mutable exponents in any seed.

Suppose the mutable part $g$ of $p$ is nonpositive and let
$J=\{j:g_j=0\}$. Then $L_{p,t}^W$ determines the entire basis
if the full subquiver on $J$ has a reddening sequence admissible
for the restriction of $W$ to $J$.
\end{mainthm}

Lemma~\ref{lem:reconstruct} recovers the basis from $L_{p,t}^W$
and the restricted family on $J$. For mutation at $i$ we take
$g_i=0$ and $g_j=-1$ for $j\ne i$. Since the potential on
$J=\{i\}$ is zero, we need only compare one element in adjacent
seeds. For general $J$, Section~\ref{sec:dependence} shows why
admissibility on the subquiver matters.

\smallskip\noindent\emph{Identification with the global cluster basis.}
Fix a reddening sequence starting at $t$. Choose an algebraic
potential $W$ for which each successive mutation is admissible.
Such potentials exist by \cite[Proposition~7.3]{DWZ}.
We show that the successor variables correspond to the
indecomposable injectives over the completed Jacobian algebra
and that this algebra is finite dimensional
(Lemma~\ref{lem:pathfinite}). We transport the based product of
the successor variables, up to a frozen factor, back to $t$.
Lemma~\ref{lem:reconstruct} with $J=\varnothing$ then identifies
the two bases (Proposition~\ref{prop:recover}).

Let $M_{h,d}^\bullet$ be the relative cohomology defined in
\S\ref{sec:coeff}, equation~\eqref{eq:relative}, using a nearby
fiber of the trace of $W$. Set $r=f\cdot d$ and $n_d=-\chi(d,d)-g\cdot d$.

\begin{mainthm}[Identification and graded coefficients]\label{thm:coeffIntro}
Suppose $D=I_n$ and some reddening sequence starting at $t$
is admissible for the algebraic potential $W$. Then $W$ is
Jacobi-finite and
\[ L_{p,t}^W=L_p,\qquad N_{g,g'}(c)=\ev_c^W\bigl(\mathbf N_{g,g'}(c)\bigr). \]
For every $f-h=g$ the Laurent coefficients satisfy
\[ [v^j]l_g(d;v)=\operatorname{rank}\bigl(e_f\smile-:M_{h,d}^{j+n_d}\longrightarrow M_{h,d}^{j+n_d+2r}\bigr). \]
Each $l_g(d;v)$ is a nonnegative integral combination of
$v^j+v^{j-2}+\cdots+v^{-j}$ with $j\ge0$ and $j\equiv n_d\pmod 2$.
\end{mainthm}

Corollary~\ref{cor:rankbound} bounds each graded coefficient by
a coefficient of $l_{-h}(d)$ and determines the degrees of strict
inequality. The formula for $N_{g,g'}(c)$ proves quantum positivity
for $D=I_n$.

\smallskip\noindent\emph{Positivity and changes of framing.}
We now allow any compatible integral form.
Write $e_i$ for the $i$th coordinate vector. For $f,h\in\N^n$
write $A_{(f,h)}(c)=N_{f,-h}(c)$. The two factors
$L_{(f,0)}$ and $L_{(-h,0)}$ are cluster monomials up to frozen
factors in the initial seed and a successor seed, respectively
(\S\ref{sec:algebra}). Increasing $f$ and $h$ by the same vector
preserves the leading degree of their product.

\begin{mainthm}[Quantum positivity and monotonicity]\label{thm:main}
For a skew-symmetric seed admitting a reddening sequence and any
compatible integral form, all structure constants of $\cL$ belong
to $\N[v^{\pm1}]$. Moreover, for each mutable vertex $i$,
\[ A_{(f+e_i,h+e_i)}(c)-A_{(f,h)}(c)\in u^{\kappa_i(1+f_i+h_i)}\N[u]. \]
The difference vanishes if $c_i=0$ and equals
$u^{\kappa_i(1+f_i+h_i)}$ if $c=e_i$.
\end{mainthm}

For $D=I_n$, the normalized structure constants have a single
parity (Corollary~\ref{cor:parity}). Unimodality can fail even
for a square. For the four-arrow Kronecker quiver, a coefficient
of $L_p^2$ is $v^2+v^{-2}$ (Example~\ref{ex:kr}).
Examples~\ref{ex:cycle} and~\ref{ex:six} treat oriented cycles.
In the latter, no seed in the mutation class is acyclic.
There we compute the coefficient $6+11v^2+6v^4+v^6$ in a product
in which neither factor is a cluster monomial up to frozen factors.

\smallskip\noindent\emph{Skew-symmetrizable seeds.}
For seeds admitting a reddening sequence, weighted parity and
a degree bound for changes of framing hold at every displacement
(Propositions~\ref{prop:weightedparity} and~\ref{prop:signed}).
In \S\ref{sec:valued} we prove positivity for skew-symmetric and
finite-type supports and for Laurent coefficients of total
displacement at most two (Proposition~\ref{prop:localpositive}). By
Theorem~\ref{thm:chain}, positivity of all structure constants
requires any two symmetrizer entries in the same connected
component to be comparable by divisibility.

\smallskip\noindent\emph{Proofs and applications.}
Building on Nakajima \cite{Nak} and Kimura and Qin \cite{KQ},
we construct $\mathbf K_g(d)$ and prove Theorem~\ref{thm:productIntro}
in \S\S\ref{sec:frame}--\ref{sec:product} by splitting the framing
(\S\ref{sec:split}).
For acyclic $Q$ the space $U_d$ is a point. In general we must
track supports over $U_d$. Sections~\ref{sec:potential}--\ref{sec:dt}
prove Theorems~\ref{thm:mutIntro} and~\ref{thm:coeffIntro}.
Section~\ref{sec:positive} proves Theorem~\ref{thm:main} and treats
polynomial frozen variables (Corollary~\ref{cor:regular}).

Section~\ref{sec:grass} interprets the \emph{ordinary $F$-polynomial}
$F_g(y)=\sum_d l_g(d;1)y^d$ for $g=f-h$ with $f,h$ of disjoint
support. For $W$ as in Theorem~\ref{thm:coeffIntro}, let
$\alpha:\mathcal J_h\to\mathcal J_f$ be a map of injectives with
socle dimensions $h,f$ over the completed Jacobian algebra.
The \emph{quiver Grassmannian} $\operatorname{Gr}_d(\ker\alpha)$
parametrizes submodules of dimension $d$. For $f=0$ its Euler
characteristic is $[y^d]F_{-h}$ (Lemma~\ref{lem:pathfinite}).

For acyclic $Q$ and general $\alpha$, the monodromy invariants in
the cohomology of $\operatorname{Gr}_d(\ker\alpha)$ form the
tautological subalgebra. Its shifted graded dimension is $l_g(d;v)$
(Theorem~\ref{thm:acyclic}). The kernel is a general representation
of a dimension vector determined by $g$. Schofield's criterion
\cite{Sch} then gives a numerical test for $[v^j]l_g(d;v)>0$.
The test applies whenever the support of $d$ is acyclic. In particular,
on such supports $[y^d]F_g>0$ if and only if $[y^{kd}]F_{kg}>0$
for each fixed $k\ge1$ (Corollaries~\ref{cor:graded-support}
and~\ref{cor:acyclic-support}). Even for an acyclic quiver, $F_g$
need not be the $F$-polynomial of any representation
(Proposition~\ref{prop:no-module}).

For arbitrary $Q$ and $\alpha$, Theorem~\ref{thm:jacobian}
expresses each graded coefficient as the rank of restriction
followed by a localized Gysin map with vanishing-cycle coefficients.
In Example~\ref{ex:jacobian} three points with trivial monodromy
give the coefficient two. Nonvanishing always implies nonemptiness
(Corollary~\ref{cor:jac-support}). The converse can fail for every
nondegenerate potential and a general morphism, even when the
Grassmannian is a single reduced point (Theorem~\ref{thm:missing}).

\section{Pointed expansions and quantum mutation}\label{sec:algebra}

\subsection{Conventions}
We use the notation of the introduction, with $n>0$.
Unless otherwise specified, $B$ is skew-symmetric and admits a
reddening sequence. We use row vectors and apply $[z]_+=\max(z,0)$
componentwise. The $i$th row $E_i$ of $E$ gives the exchange at $i$
as in \cite[\S1]{FL}. The matrix of \cite{BZ} is $-E^{\tpose}$.
The quantum torus has $R$-basis $\{X^p:p\in\Z^m\}$ with
$X^p X^q=v^{\Lambda(p,q)}X^{p+q}$. The quantum upper cluster
algebra $\cU$ is the intersection of all mutation-equivalent tori
in their common skew field. The \emph{bar involution} fixes the
$X^p$, sends $v$ to $v^{-1}$ and reverses products. We first take $D=I_n$. This choice is always possible
with principal coefficients. Indeed, $E=(B\mid -I_n)$ admits the form
$\Lambda=\left(\begin{smallmatrix}0&-I_n\\ I_n&-B\end{smallmatrix}\right)$.
We treat arbitrary compatible forms in \S\ref{sec:weight} and
\S\ref{sec:other}.
All Laurent and basis expansions below are finite.

In the \emph{dominance order}, $p-aE\preceq_t p$ for $a\in\N^n$.
Compatibility makes the displacement $a$ unique. A Laurent polynomial
is \emph{pointed} at $p$ if it has leading term $X^p$ and all
other exponents are strictly smaller. In particular $L_p$ is
pointed at $p$. For $D=I_n$ its coefficients $l_g(a)=l_g(a;v)$ are
bar invariant and depend only on $B,g,a$ \cite[Theorem~1.1]{FL}.

For pointed factors of degrees $p,q$ with mutable parts $g,g'$,
brackets divide the product by its leading coefficient. Thus
\[ [L_p L_q]=v^{-\Lambda(p,q)}L_pL_q=\sum_{c\in\N^n}N_{g,g'}(c)L_{p+q-cE}. \]
Indeed, every maximal degree in a finite basis expansion survives,
so every degree on the right belongs to $p+q-\N^nE$.

At displacements $a,b$ of the two factors, the exponent of $u$
in the normalized product of the based monomials is
\begin{equation}\label{eq:power}
 k_{g,g'}(a,b)=g\cdot b-g'\cdot a-aBb^{\tpose}.
\end{equation}
This follows by expanding $\Lambda(p-aE,q-bE)-\Lambda(p,q)$.
Comparing Laurent coefficients at displacement $d$ gives
\begin{equation}\label{eq:desired}
 \sum_{a+b=d} u^{k_{g,g'}(a,b)}l_g(a)l_{g'}(b)
  =\sum_{c+e=d} N_{g,g'}(c)\,l_{g+g'-cB}(e).
\end{equation}
Since $l_{g+g'-dB}(0)=1$, this determines $N_{g,g'}(d)$ by
induction on $|d|=\sum_i d_i$. In particular the normalized
constants depend only on the mutable data. In \S\ref{sec:product} we realize this recursion by direct sums.

\subsection{Two cluster monomials and triangular expansion}\label{sec:unique}
For $h\in\N^n$ let $I_h$ be the \emph{injective cluster monomial}
of \cite[\S1]{FL}. At the end of a reddening sequence the mutable
cluster variables have mutable degrees $-e_i$ up to permutation.
We call this seed, with this relabeling, a \emph{successor seed}.
The based monomial with mutable exponents $h$ in that seed has a
unique frozen translate of degree $(-h,0)$ in the initial seed.
This is $I_h=L_{(-h,0)}$, since localized cluster monomials belong
to $\cL$ \cite[Theorem~2.8]{FL}. Here \emph{localized} allows
arbitrary integral exponents on the frozen variables.
Write $C_h(a)=l_{-h}(a)$ for its coefficient at displacement $a$
and $C_h(a;1)$ for its value at $v=1$.
We use commuting variables $y_i$ to record these coefficients in
the polynomial $C_h(y)=\sum_a C_h(a)y^a$. Since $I_h$ and $I_{h'}$ are based
monomials in the same successor seed, $[I_h I_{h'}]=I_{h+h'}$.

For $\framing=(f,h)\in\N^n\times\N^n$ define $g=f-h$ and $A_{\framing}(a)$ by
\[ [X^{(f,0)} I_h]=\sum_{a\in\N^n} A_{\framing}(a)\,L_{(g,0)-aE}, \]
so $A_{\framing}=N_{f,-h}$. Triangularity \cite[Proposition~2.7]{FL} gives
$A_{\framing}(0)=1$ and $A_{\framing}(a)\in u\Z[u]$ for $a\ne0$. By
\eqref{eq:power},
\begin{equation}\label{eq:factor}
 u^{f\cdot d} C_h(d)=\sum_{a+b=d} A_{\framing}(a)\,l_{g-aB}(b).
\end{equation}
We record the \emph{uniqueness of triangular expansion} used below.
Suppose that for each full degree $p$ we know a pointed polynomial $T_p$
with an expansion
\[ T_p=B_p+\sum_{a\ne0} t_p(a)B_{p-aE},\qquad t_p(a)\in u\Z[u], \]
where each $B_p$ is bar invariant and pointed at $p$.
Then the $T_p$ determine both the $B_p$ and the $t_p(a)$.
Indeed, compare coefficients at $p-dE$ simultaneously for all $p$,
in order of increasing $|d|$. The leading coefficients are one.
For $d\ne0$, subtract the known terms with $0\ne a\le d$, $a\ne d$.
The Laurent coefficient of $B_p$ at $p-dE$ and the scalar $t_p(d)$ are
the two parts of the remainder in the direct sum of abelian groups
\[ \Z[v^{\pm1}]=\Z[v+v^{-1}]\oplus u\Z[u]. \]
This is the finite triangular argument of \cite[\S2.4]{FL}.
For example, \eqref{eq:factor} determines all $l_g(d)$ once we
choose one pair $f-h=g$ for each $g$ and know the corresponding
$C_h$.

Let $A_0$ be the localization of $\Z[u]$ at the polynomials with
constant term $\pm1$. The \emph{common crystal lattice}
of \cite[Theorem~1.1]{FL} is the $A_0$-span of $\cL$ in
$\Q(v)\otimes_R\cU$. Its \emph{residue coordinates} are the
coefficients in this basis evaluated at $u=0$. In particular,
$[X^{(f,0)} I_h]$ and $L_{(g,0)}$ have the same residue.
The lattice is independent of the seed, and its residue
coordinates agree under \emph{tropical mutation}.
At vertex $j$ this sends $p_j$ to $-p_j$ and $p_i$ to
$p_i+[E_{ji}]_+p_j-E_{ji}[p_j]_+$ for $i\ne j$.
The global cluster basis element
$L_p$ is the unique bar-invariant element of $\cU$ in this
lattice with residue one at $p$ and zero elsewhere.

\subsection{Signed quantum mutation}\label{sec:signed}
Choose a reddening sequence $(k_1,\ldots,k_s)$ for $B$ with no
consecutive repetitions, as we may by involutivity of mutation.
For principal coefficients the \emph{$c$-vectors} are the columns
of the frozen part of $-E^{\tpose}$ after mutation. Its mutable
part is initially $B$. For the step at $k=k_j$, write $\gamma_i$
for the $c$-vectors just before that step, viewed as rows. Write
$\epsilon_j$ for the sign of $\gamma_k$ and $\delta_j=\epsilon_j\gamma_k$.
Thus $\delta_j\in\N^n\setminus\{0\}$. With $B^{\rm cur}$ the current
mutable matrix, the update is
\begin{equation}\label{eq:c}
 \gamma'_k=-\gamma_k,\qquad
 \gamma'_i=\gamma_i+[\epsilon_j B^{\rm cur}_{ki}]_+\,\gamma_k\quad(i\ne k),
\end{equation}
with initial vectors $e_i$. We use sign coherence \cite{NZ,GHKK}
and the fact that the final $c$-vectors form the negative of a
permutation matrix \cite[Proposition~2.4]{Kel}. The identity
$B^{\rm cur}_{ij}=\gamma_i B\gamma_j^{\tpose}$ follows by induction
from \eqref{eq:c} and matrix mutation.

For $r\in\Z$ define
\[ \Psi_r(z)=\begin{cases}
 \prod_{i=1}^r(1+u^{2i-1}z)^{-1}&r\ge0,\\
 \prod_{i=1}^{-r}(1+u^{1-2i}z)&r<0 .
\end{cases} \]
For $0\ne\delta\in\Z^n$ write $Y_\delta=X^{-\delta E}$. Define
$T_\delta$ on based monomials by
\[ T_\delta(X^p)=\Psi_{\delta\cdot g}(Y_\delta)X^p, \]
where $g$ is the mutable part of $p$. The commutation rule
$X^pY_\delta=u^{2\delta\cdot g}Y_\delta X^p$ and the identity
$\Psi_{r+s}(z)=\Psi_r(z)\Psi_s(u^{2r}z)$ give multiplicativity.
This map is injective. Indeed, the multiplier is the same for
all terms with a given value of $\delta\cdot g$, and clearing
the denominators preserves this grading since $\delta B\delta^{\tpose}=0$.
Thus $T_\delta$ extends to the skew field. It fixes $Y_\delta$,
so replacing $\Psi_r$ by its reciprocal gives the inverse.

\begin{lem}\label{lem:order}
For every $h\in\N^n$ the injective cluster monomial is
\[ I_h=T_{\delta_1}^{\epsilon_1}\cdots T_{\delta_s}^{\epsilon_s} \bigl(X^{(-h,0)}\bigr). \]
\end{lem}
\begin{proof}
At a single mutation use $E,\Lambda$ temporarily for the current
data. The monomial map $\tau_\epsilon$ sends $e'_k$ to
$-e_k+[\epsilon E_k]_+$ and sends $e'_i$ to $e_i$ for $i\ne k$.
It preserves the based multiplication between the two tori by
the mutation rule for $\Lambda$ \cite[\S\S3--4]{BZ}.
The pullback of mutation is
$X'^{\,p}\mapsto T_{\epsilon e_k}^{\epsilon}(X^{\tau_\epsilon(p)})$.
Indeed, for $a=-e_k+[\epsilon E_k]_+$ we have
\[ T_{\epsilon e_k}^{\epsilon}(X^a) =(1+u^{-\epsilon}Y_{\epsilon e_k})X^a =X^{-e_k+[E_k]_+}+X^{-e_k+[-E_k]_+}. \]
All other generators are fixed.

Exchange matrix mutation gives $\tau_\epsilon(E'_k)=-E_k$ and
$\tau_\epsilon(E'_i)=E_i+[\epsilon B_{ki}]_+ E_k$ for $i\ne k$.
Thus the preceding monomial maps transport $Y_{\epsilon_j e_{k_j}}$
at step $j$ to $Y_{\delta_j}$ in the initial torus by \eqref{eq:c}.
The commutation exponent with each monomial is preserved, so the
transported automorphism is $T_{\delta_j}$. Moving the monomial
maps to the right gives the composition in the statement.

The final $c$-vectors are the negatives of the coordinate vectors
up to permutation. Pairing the transported exchange rows with the
transported exponents by $\Lambda$ shows that the mutable part of
the transported exponent is the negative of the final mutable
exponent up to the same permutation. A frozen translate therefore
gives $(-h,0)$, as required.
\end{proof}

\smallskip\noindent\emph{Squarefree displacements.}
Write $[m]=(u^m-u^{-m})/(u-u^{-1})$ for $m\in\Z$. In computing
$C_h(d)$ for $d_j\le1$ we may discard all displacements outside
$0\le a\le d$. To see this, take principal coefficients and
multiply the frozen generators by central variables $s_j$.
The monomial $Y_\delta$ acquires the factor $s^\delta$.
In the rational expressions of Lemma~\ref{lem:order}, each
factor to be inverted is one at $s=0$, since the $\delta_j$
are nonzero and nonnegative. We may thus evaluate these expressions
modulo $(s_j^{d_j+1}:1\le j\le n)$, using finite geometric sums
for the inverses. The same argument works for any $d\in\N^n$.

For squarefree $d$ we have $(s^\delta)^2=0$ for every such
$\delta$. At a term of current mutable exponent $x$ the operator
$T_\delta^\epsilon$ preserves the term and adds its translate
by $-\delta E$ with multiplier $-\epsilon[\delta\cdot x]$.
Indeed this is the linear term of $\Psi_{\delta\cdot x}^\epsilon$
after including the factor $u^{-\delta\cdot x}$ from based
multiplication. The operators act from right to left.

\subsection{Parity}\label{sec:weight}
For this calculation allow any skew-symmetrizable $B$ with a
reddening sequence and any compatible form.
We use $BD=-DB^{\tpose}$ and write $\langle x,a\rangle=xDa^{\tpose}$.
By \cite[\S\S1--2]{FL} the identities \eqref{eq:desired}
and \eqref{eq:factor} hold with this pairing in place of the
dot product and with $aBDb^{\tpose}$ in place of $aBb^{\tpose}$.

For the analogous parity formula for theta functions, see
\cite[Proposition~3.11]{DM}. Define, modulo two,
\[ \lambda_D(a)=\sum_i\kappa_i a_i+\sum_{i<j} B_{ij}\kappa_j a_i a_j. \]

\begin{prop}\label{prop:weightedparity}
For $g=f-h$ the exponents in $l_g(d)$ and $A_{(f,h)}(d)$
have parity $\lambda_D(d)+\langle g,d\rangle$.
The exponents in $N_{g,g'}(d)$ have parity
$\lambda_D(d)+\langle g+g',d\rangle$.
\end{prop}
\begin{proof}
We work with principal coefficients by \cite[Theorem~1.1]{FL}
and \eqref{eq:desired}. Choose a quadratic refinement $q$ of
$\Lambda$ modulo two satisfying $q(E_i)=\kappa_i$. This means
$q(x+y)=q(x)+q(y)+\Lambda(x,y)$ modulo two. Such a choice exists
since the $E_i$ are independent modulo two and we can prescribe
the values on a basis. Then $q(aE)=\lambda_D(a)$, since
$E\Lambda E^{\tpose}=BD$. The assignments $v\mapsto-v$ and
$X^x\mapsto(-1)^{q(x)}X^x$ define an involution of the quantum
torus and its skew field.

Under mutation at $k$ the two exchange monomials have the same
sign, since their exponents differ by $E_k$ and
$\Lambda(E_k,-e_k+[-E_k]_+)=\kappa_k$. Hence the involution acts
in the new torus by the refinement $q\circ\tau_+$. The row mutation
formula gives $\tau_+(E'_k)=-E_k$ and
$\tau_+(E'_i)=E_i+m E_k$ for $i\ne k$, where $m=[-B_{ik}]_+$.
Thus the change in $q(E_i)$ is $\kappa_k m(1+B_{ik})$, which
is even. The sign rule persists along every mutation sequence.

Denote the involution by $\sigma$. For each $p$ with mutable part
$g$, choose $h$ with $h,g+h\ge0$. Both factors of
$P_p=[X^{p+(h,0)}I_h]$ are localized cluster monomials, hence
eigenvectors. The leading term gives $\sigma(P_p)=(-1)^{q(p)}P_p$.
Since $\sigma$ commutes with bar, the elements
$(-1)^{q(p)}\sigma(L_p)$ are bar invariant and pointed at $p$.
Applying $\sigma$ to the triangular expansions of the $P_p$
gives triangular expansions in this family, since $u\mapsto-u$
preserves $u\Z[u]$. Uniqueness in \S\ref{sec:unique} gives
$\sigma(L_p)=(-1)^{q(p)}L_p$.

Now $q(p-dE)-q(p)=\lambda_D(d)+\langle g,d\rangle$ modulo two.
Comparing Laurent coefficients gives the assertion for $l_g(d)$.
For a second degree $p'$ with mutable part $g'$, the normalized
product $[L_pL_{p'}]$ has the sign of its leading monomial.
The same comparison in the global cluster basis gives the parity
of $N$, including $A$.
\end{proof}

\section{Framed quiver representations}\label{sec:frame}

\subsection{Quotients and framings}
In \S\S\ref{sec:frame}--\ref{sec:product} we work with an arbitrary
finite quiver $Q$ without loops or two-cycles. We impose no reddening
hypothesis. Write $A_{ij}$ for the number of arrows from $i$ to $j$,
set $B=A^{\tpose}-A$ and $C=I_n-A$, and use
the Euler form $\chi(a,b)=aCb^{\tpose}$, so that
$C-C^{\tpose}=B$. For a dimension vector $d$, let $V_i=\C^{d_i}$,
$G_d=\prod_i\GL(V_i)$, and let
\[ R_d=\bigoplus_{\alpha:i\to j}\Hom(V_i,V_j),\qquad U_d=R_d\ssq G_d. \]
Here $\ssq$ denotes the affine quotient. Its closed points are semisimple
representations up to isomorphism. The origin $0_d$ represents the direct
sum of the vertex simples. The fiber $R_d^{\nil}$ over it consists of
nilpotent representations. Indeed the invariant ring is generated by
traces of oriented cycles \cite[Theorem~1]{LBP}, and a representation has only vertex simples as composition factors
if and only if all sufficiently long paths act by zero. We write
$x_p$ for the composition of arrow maps along a path $p$.

A pair of framing vectors $\framing=(f,h)\in\N^n\times\N^n$ specifies maps
\[ I_i:\C^{f_i}\longrightarrow V_i,\qquad J_i:V_i\longrightarrow\C^{h_i}. \]
We denote by $Y_{\framing,d}$ the affine quotient of the triples $(x,I,J)$,
$x\in R_d$, by $G_d$. Equivalently, add a single vertex of dimension
one with $f_i$ arrows to $i$ and $h_i$ arrows from $i$. The scalar at
the new vertex can be absorbed in the diagonal scalar of $G_d$.
By \cite[Theorem~1]{LBP}, the invariants are generated by
the unframed traces and the entries of $J_j x_p I_i$ for paths $p:i\to j$.
Paths of length zero are allowed. Setting the framing maps to zero gives a closed embedding
$i_{\framing,d}:U_d\hookrightarrow Y_{\framing,d}$. Its image,
the \emph{unframed locus}, is cut out by the framed path entries.

Call a triple \emph{costable} if the only subrepresentation of $x$ in
$\ker J$ is zero. Equivalently, the maps $J_j x_p$ starting at a given
vertex have zero common kernel there. The quotient of the costable
open set by $G_d$ is a smooth variety $\widetilde Y_{\framing,d}$. We have a
projective morphism
\[ \pi_{\framing,d}:\widetilde Y_{\framing,d}\longrightarrow Y_{\framing,d}. \]
Indeed, in King's stability criterion \cite[\S2 and Proposition~3.1]{King}, take weight $-1$
on each old vertex and weight $|d|$ on the new vertex, using the
convention that a proper nonzero subobject must have positive weight.
A proper nonzero subobject has negative weight exactly when its
framing space is zero. No such subobject has weight zero, so
semistability equals stability. The action of $G_d$ on the costable
locus is free, since the images of an automorphism minus the identity
form a subrepresentation in $\ker J$. The quotient is locally a
principal bundle, as one also sees by choosing bases among the
covectors $J_jx_p$. When nonempty it has dimension
\[ \Delta_{\framing,d}=(f+h)\cdot d-\chi(d,d). \]

We use the notation
\[ X_{h,d}=\widetilde Y_{(0,h),d},\qquad \pi_h=\pi_{(0,h),d}:X_{h,d}\longrightarrow U_d. \]
In fact $Y_{(0,h),d}=U_d$ by the description of the invariants.
Let $\mathcal V_i$ be the rank $d_i$ bundle on $X_{h,d}$ associated
to the standard representation of $\GL(V_i)$. Costability is
independent of $I$, so $\widetilde Y_{\framing,d}$ is the total
space of the bundle
\[ \mathcal E_f=\bigoplus_i\mathcal V_i^{\oplus f_i}\quad\text{on }X_{h,d}. \]
In a costable triple the vanishing of all $J_j x_p I_i$ forces
$I=0$. This holds in families by the local choices of bases above.
Thus the inverse image of $U_d$ under $\pi_{\framing,d}$ is the
zero section of $\mathcal E_f$.

\subsection{The unframed summands}
We use rational constructible complexes on complex algebraic
varieties, with the middle perversity. All sheaf operations are
derived. We denote perverse cohomology by $\pH^j$ and normalize
intersection complexes to be perverse. For an irreducible variety
$Y$, we write $\IC_Y$ for the intersection complex of the constant
local system on its smooth locus.
Write $\cP_{\framing,d}=\pi_{\framing,d*}\Q[\Delta_{\framing,d}]$, taking the zero complex
if the source is empty. The decomposition theorem \cite{BBD,Saito}
expresses it as a direct sum of shifted simple perverse sheaves.
By a \emph{semisimple complex} we mean such a direct sum. Let
$\cK_{\framing,d}$ on $U_d$ be specified up to isomorphism by requiring that
$i_{\framing,d*}\cK_{\framing,d}$ consist of all summands of $\cP_{\framing,d}$
supported on $i_{\framing,d}(U_d)$, with their shifts and multiplicities.
Equivalently we select the summands separately in each perverse degree.
This operation is well defined on isomorphism classes. In particular
$\cK_{\framing,d}$ is Verdier self-dual, since $\cP_{\framing,d}$ is.
By proper base change along the zero section,
\begin{equation}\label{eq:zero}
 i_{\framing,d}^*\cP_{\framing,d}\simeq\cP_{(0,h),d}[f\cdot d].
\end{equation}
The restriction in \eqref{eq:zero} includes contributions from
summands whose supports extend outside $U_d$. In \S\ref{sec:unframed} we compute
these contributions and isolate
$\cK_{\framing,d}$ by comparing the two restrictions
$i_{\framing,d}^!$ and $i_{\framing,d}^*$.

\subsection{Vanishing cycles at the origin}\label{sec:cycles}
Let $W$ be an algebraic potential as in the introduction.
For each occurrence of an arrow $a$ in a cycle, delete that
occurrence and read the remaining path starting just after it.
The sum of these paths is the \emph{cyclic derivative} of the
cycle with respect to $a$. We extend this operation linearly
and write $\partial_a W$ for the resulting derivative.
The \emph{completed Jacobian algebra} is the quotient of the
arrow-ideal completion of $\C Q$ by the closed ideal generated
by the cyclic derivatives of $W$.
A finite-dimensional nilpotent module over this algebra is
a nilpotent representation satisfying the derivative relations.

The trace of $W$ defines a function $w_d$ on
$U_d$. For a function $w$ we write
$\cyc_w=\phi_w[-1]$ for the shifted vanishing cycle functor, with
$\cyc_0$ the identity. It is perverse exact and commutes with
Verdier duality \cite[Theorems~4.21 and~4.22]{Dimca}. Define
\[ \ev_d(K)=\sum_j\dim H^j\bigl((\cyc_{w_d}K)_{0_d}\bigr)\,v^j \]
for a bounded constructible complex $K$ on $U_d$. Thus $\ev_d$
is additive on direct sums and $\ev_d(K[k])=u^k\ev_d(K)$.

Suppose that, near $0_d$, the support of $\cyc_{w_d}K$ is contained
in $\{0_d\}$. Perverse cohomology then agrees there with ordinary
cohomology, so
\begin{equation}\label{eq:normal}
 \ev_d(K)=\sum_j\dim H^0\bigl((\cyc_{w_d}\pH^j K)_{0_d}\bigr)\,v^j.
\end{equation}
In particular, $\ev_d(K)$ is bar invariant if $K$ is Verdier
self-dual, and belongs to $u\N[u]$ if $K$ has strictly negative
perverse degrees. The support condition passes to shifts and
direct summands. It also passes to Verdier duals, since duality
commutes with restriction to an open set.

For unframed representations, write $\sigma:U_a\times U_b\to U_{a+b}$
for direct sum. It is finite \cite[Lemma~3.20]{Dav}. The inverse image
of $0_{a+b}$ consists of $(0_a,0_b)$ and $w_{a+b}\sigma=w_a+w_b$.
Proper base change for vanishing cycles and the Thom--Sebastiani
isomorphism \cite[Proposition~4.19 and Theorem~4.30]{Dimca} give
\begin{equation}\label{eq:TS}
 \ev_{a+b}\bigl(\sigma_*(K\extp K')\bigr)
    =\ev_a(K)\ev_b(K').
\end{equation}
Here $K$ and $K'$ are bounded constructible complexes on $U_a$
and $U_b$, respectively, and $\extp$ denotes external tensor product. This identity holds without the preceding
support condition.

\section{Splitting the framing}\label{sec:split}

Splitting the framing realizes the factor $u^{k_{g_1,g_2}(a,b)}$
in \eqref{eq:desired} as a cohomological shift. The decomposition below holds for the direct images of
constant sheaves before we take vanishing cycles.

\subsection{The torus action}
Write $\framing=\framing_1+\framing_2$ with $\framing_i=(f_i,h_i)$ and $g_i=f_i-h_i$
for $i=1,2$. The subscripts here label the two parts of the framing.
Split the incoming and outgoing spaces at every vertex accordingly.
We let $\C^\times$ act with weight one
on the first part of both spaces and weight zero on the second part.
It acts by inverse change of basis on the source of $I$ and by change
of basis on the target of $J$.

Let $\mathrm{Fix}_d$ be the fixed locus in $Y_{\framing,d}$ and $Y_d^+$ the locus with a
limit as the parameter tends to zero. Let $j:Y_d^+\to Y_{\framing,d}$ be the
inclusion and $p:Y_d^+\to \mathrm{Fix}_d$ the limit map. The traces and the framed path entries give equivariant
coordinates on the affine quotient. Thus $Y_d^+$ is cut out by
the negative-weight coordinates, and $p$ sets the positive-weight
coordinates to zero. We use the functor of
\emph{hyperbolic restriction} \cite{Braden} in the convention
$\Hyp_d=p_! j^*$. The corresponding restriction construction for graded quiver varieties
is used in \cite[\S3.5]{Nak} and \cite[\S2.4]{KQ}. We compute it
directly here.

The sets below carry their reduced structures. For $a+b=d$ we have a
finite morphism
\[ m_{a,b}:Y_{\framing_1,a}\times Y_{\framing_2,b}\longrightarrow \mathrm{Fix}_d . \]
Take the direct sum at the old vertices, use the maps for the two
framing spaces separately, and keep a single framing vertex. The
unframed traces add, the two diagonal families of path entries come
from their respective factors, and the cross terms vanish. These
formulas also show that the map descends to the affine quotients.
The only pair over the origin is the pair of origins. In fact, all
path entries of both factors vanish, and their unframed semisimple
parts sum to a representation with only vertex simples. To prove
finiteness, grade the coordinate rings by scaling all arrows, including
the framing arrows. This gives a graded map $A'\to A''$ of finitely
generated positively graded algebras with $A'_0=A''_0=\C$. The
fiber over the origin is a point, hence $\dim_\C A''/A'_+A''<\infty$,
where $A'_+$ is the ideal of positive degrees. Lifts of a homogeneous
basis of this quotient generate $A''$ over $A'$ by induction on degree.
The unframed locus $U_d$ is fixed pointwise.

\subsection{Hyperbolic restriction}

\begin{prop}\label{prop:split}
There is an isomorphism of constructible complexes
\begin{equation}\label{eq:split}
 \Hyp_d\cP_{\framing,d}\ \simeq\
 \bigoplus_{a+b=d} m_{a,b*}
  \bigl(\cP_{\framing_1,a}\extp\cP_{\framing_2,b}\bigr)
   [k_{g_1,g_2}(a,b)] .
\end{equation}
In particular $\Hyp_d\cP_{\framing,d}$ is semisimple, as is the hyperbolic
restriction of every direct summand of $\cP_{\framing,d}$.
\end{prop}

\begin{proof}
Write the two incoming maps as $I^1,I^2$ and the two outgoing maps as
$J^1,J^2$. The negative-weight coordinates are the entries of
$J^2x_pI^1$. Thus $Y_d^+$ is defined by $J^2x_pI^1=0$
for all paths $p$. On the inverse image of $Y_d^+$ in
$\widetilde Y_{\framing,d}$ let $V^1$ be the largest subrepresentation in
$\ker J^2$, and let $V^2=V/V^1$. The path equations imply
$\operatorname{im}I^1\subset V^1$. The representation $V^1$ is costable for $J^1$, and $V^2$
is costable for the map induced by $J^2$. Stratify the inverse image
by $a=\dim V^1$ and $b=d-a$. This gives a finite filtration by closed
subsets, since the coordinates of $a$ are upper semicontinuous by
the common kernel description using paths of length at most $|d|$.
One can order the strata by decreasing $|a|$, separating the disjoint
pieces of each fixed total dimension.

The stratum for $(a,b)$ maps to
$\widetilde Y_{\framing_1,a}\times\widetilde Y_{\framing_2,b}$ by the induced
framed representations. This is a vector bundle of rank
\[ r_{21}=-\chi(b,a)+f_2\cdot a+h_1\cdot b. \]
Indeed, choose a splitting of the underlying graded vector spaces.
The free off-diagonal data are an arrow map $V^2_i\to V^1_j$ for each
$i\to j$, the component of $I^2$ in $V^1$, and the component of $J^1$
on $V^2$. All such data give costable triples, since a subrepresentation
in $\ker J$ projects to zero in $V^2$ and then vanishes in $V^1$.
Write $x^1,x^2$ for the induced representations. Changing the
splitting translates the data by the image of the bundle map
\[ t\longmapsto\bigl((t_j x^2_\alpha-x^1_\alpha t_i)_{\alpha:i\to j},\,tI^2,\,-J^1t\bigr),\qquad t\in\bigoplus_i\Hom(V^2_i,V^1_i), \]
where $I^2$ and $J^1$ now denote the induced framing maps. An
element in the kernel intertwines the two representations and
has image in $\ker J^1$, hence vanishes by costability. The quotient of the vector bundles therefore
has the stated rank, and the construction descends by change of bases.
The limit map to $\mathrm{Fix}_d$ on the stratum is the projection of this bundle
followed by the two projective maps and $m_{a,b}$, as can be read from
the traces and path entries.

Proper base change for $\pi_{\framing,d}$ and compactly supported pushforward
along the bundle now give the term on the right of \eqref{eq:split}
with shift
\begin{align*}
 \Delta_{\framing,d}-\Delta_{\framing_1,a}-\Delta_{\framing_2,b}-2r_{21}
 &= -\chi(a,b)+\chi(b,a)+g_1\cdot b-g_2\cdot a\\
 &= k_{g_1,g_2}(a,b).
\end{align*}
To split the filtration we work with mixed Hodge modules.
The stratum contributes the proper direct image of the constant
complex on the smooth product, shifted by
$[\Delta_{\framing,d}-2r_{21}]$ and Tate twisted by $(-r_{21})$.
Hence it is pure of weight $\Delta_{\framing,d}$ by
\cite[(4.5.2)]{Saito}. For two pure complexes $A,B$ of the same
weight $w$, \cite[(4.5.3)--(4.5.4)]{Saito} gives $\Hom(A,B[1])=0$.
Indeed both complexes split into their cohomology, and
$\operatorname{Ext}^{i-j+1}(\pH^i A,\pH^j B)=0$ since
$w+i<(w+j)+(i-j+1)$. Thus the localization triangles split.
Induction proves \eqref{eq:split} after forgetting the Hodge
structures. In particular, restriction to the closed stratum $a=d$
induces a split surjection after applying $p_!$. We will use
this specific map in the proof of Proposition~\ref{prop:stable}.
For the assertion about summands, any direct summand of a semisimple
complex is semisimple. Its perverse cohomology sheaves are direct
summands, and any splitting of the full complex inducing the identity
on perverse cohomology gives a splitting on the summand by inclusion
and projection.
\end{proof}

\section{Unframed summands and Euler classes}\label{sec:unframed}

We decompose $\cP_{\framing,d}$ according to the simple
summand containing the framing vertex. We then describe the part
supported on $U_d$ as the image of cup product by an Euler class.

\subsection{The simple summand at the framing vertex}
Fix $d$ and suppose $f,h\ge d$ coordinatewise.
Write $\cI_{\framing,a}=\IC_{Y_{\framing,a}}$ for $0\le a\le d$.
The closed points of $Y_{\framing,d}$ are semisimple representations of the enlarged
quiver. Exactly one simple summand has a nonzero space at the framing
vertex. We call the vector of its dimensions at the old vertices the
\emph{framed dimension}. A representative of this simple summand is
both generated by the images of $I$ and costable. These two conditions
also suffice for simplicity. For every $a\le d$ there is a dense open set
of simple representations in $Y_{\framing,a}$, since we can take every $I_i$
surjective and every $J_i$ injective. Over the simple locus there is only one orbit in each fiber, and it
is costable. On the open subset where specified maximal minors of
$J_i I_i$ are invertible we have explicit quotient charts, described
below. In particular $\pi_{\framing,a}$ is generically an isomorphism and $\cI_{\framing,a}$ is a summand of
$\cP_{\framing,a}$ with shift zero.

For $a+b=d$, direct sum with an unframed representation gives
\[ s_{a,b}:Y_{\framing,a}\times U_b\longrightarrow Y_{\framing,d}. \]
This map is finite by \cite[Lemma~3.20]{Dav}
applied to the enlarged quiver.
For a simple perverse sheaf $K$ on $U_b$, the complex $s_{a,b*}(\cI_{\framing,a}\extp K)$ is simple
perverse. The map on the support is generically one-to-one since the
first factor is generically simple, and finite direct image commutes
with intermediate extension \cite[\S\S2,4]{BBD}. These facts apply also
when $a=0$ or $b=0$.

For $0\le a\le d$ set
\[ \framing/a=(f-aC,\ h-aC^{\tpose}). \]
Both vectors are at least $b=d-a$, since $C=I_n-A$ and $A$
has nonnegative entries. Their difference is $g-aB$, where
$g=f-h$.
The following decomposition plays the role of the transversal slice
description for graded quiver varieties in \cite[\S3.2]{Nak}
and \cite[Theorem~2.4.10]{KQ}. For the algebraic charts in the
bipartite case, see \cite[Lemma~4.3]{Li}.
Here the complement of the framed simple can contain arbitrary
semisimple representations of $Q$, so the multiplicity spaces in the
acyclic case are replaced by complexes on $U_b$.

\begin{prop}\label{prop:decomp}
For $f,h\ge d$ coordinatewise there is an isomorphism
\begin{equation}\label{eq:decomp}
 \cP_{\framing,d}\ \simeq\
 \bigoplus_{a+b=d} s_{a,b*}
  \bigl(\cI_{\framing,a}\extp\cK_{\framing/a,b}\bigr).
\end{equation}
\end{prop}

\begin{proof}
\emph{A product chart.} At each vertex choose $a_i$ specified
columns of $I_i$ and $a_i$ specified rows of $J_i$. Denote the
corresponding maps by $I_i^0$ and $J_i^0$. Take the open set where
$J_i^0 I_i^0$ is invertible for every $i$. These minors are invariant.
In this open set we have a direct sum
\[ V_i=\operatorname{im} I_i^0\oplus\ker J_i^0. \]
Use $I_i^0$ to identify the first space with $\C^{a_i}$ and leave
the second space, of dimension $b_i$, subject to change of basis.
The data between the first spaces, including their framing maps,
give exactly the corresponding open set $O_a$ of $Y_{\framing,a}$.
It is smooth, being a product of general linear groups and affine
spaces. The remaining data give a representation of dimension $b$
with the original arrows and two new framings. At $i$ there are
$f_i-a_i$ remaining incoming columns and $h_i-a_i$ outgoing rows.
Each arrow $j\to i$ adds $a_j$ incoming columns, and each arrow
$i\to j$ adds $a_j$ outgoing rows. These are precisely the framings
$\framing/a$.

These coordinates give a slice on which $I_i^0$ is the standard
inclusion into the first summand and $J_i^0=(J_i^0 I_i^0,0)$.
It meets every orbit and leaves only the changes of bases in the
second summands. More precisely, the original open representation
space is the associated bundle for $G_b\subset G_d$ with this slice
as fiber. Local bases of the kernels give the trivializations.
Taking the affine quotient gives $O_a\times Y_{\framing/a,b}$.

A subrepresentation in $\ker J$ lies in the second spaces and
is killed by every arrow component to the first spaces.
Conversely, a subrepresentation of the remaining data killed by
the new outgoing maps gives such a subrepresentation. The two
costability conditions therefore agree. On this chart $\pi_{\framing,d}$ is
$\id_{O_a}\times\pi_{\framing/a,b}$. The locus of framed dimension exactly
$a$ is $O_a\times U_b$. For a
semisimple representative the image of $I_i^0$ is contained in the
framed simple. Thus the framed dimension is at least $a$. Equality
forces the first spaces to be precisely that simple at the old
vertices and the kernels to be the unframed summand. Conversely, for
a point of $O_a\times U_b$ we can take the direct sum of the first
simple and the unframed semisimple representation. The shifts agree because
$\Delta_{\framing,d}=\dim O_a+\Delta_{\framing/a,b}$, so on this chart the
direct image is $\Q_{O_a}[\dim O_a]\extp\cP_{\framing/a,b}$.

\smallskip\noindent\emph{Moving a point into the chart.}
We move a point of framed dimension $a$ into this chart by
automorphisms preserving the simple constituents of
$\pH^j\cP_{\framing,d}$. On the framed simple, the incoming
columns transported along paths span each vertex space, even
when the columns at that vertex alone do not. Besides changes of framing bases,
we may add to an incoming column at $i$ a scalar multiple of a different
column transported along a path ending at $i$. The path uses only old
arrows. This is an invertible shear of the representation space commuting
with the base changes and preserving costability. For outgoing rows
we can likewise add another row composed with a path. The common kernel
of all rows composed with paths is unchanged by the latter operation.
These automorphisms act on both sides of $\pi_{\framing,d}$. They preserve
the framed dimension, since they preserve the spans of all path images
and of all path covectors, and act separately on the framed simple and
the unframed summand of a semisimple representative.

If the incoming columns span less than $a_i$ at $i$, a change of
framing basis gives a zero column there. Replace it by a path image
outside the current span using a shear. Repetition makes the columns
span at each vertex. Dually, costability of the framed simple lets us make the outgoing
rows span its dual spaces. We may now move the point into the specified
chart. Each simple constituent of the direct image is preserved up to
isomorphism by these operations. Indeed the operations permute the finite set of
constituents, and the groups in question are generated by additive
or multiplicative one-parameter groups over $\C$, which have no
nontrivial finite quotients.

\smallskip\noindent\emph{Extension from the chart.}
The framed dimension is constant on a dense open part of each
irreducible support. For instance its $i$th coordinate is the rank of
the matrix of all composites of an incoming path ending at $i$ with
an outgoing path starting there, evaluated on a semisimple representative.
Generation and costability of the framed simple give this rank, and paths
of length at most $|d|$ in each direction suffice by stabilization
of the spans. These ranks are lower semicontinuous. Thus nowhere
on the support can the framed dimension exceed its generic value
$a$. The preceding automorphisms show that the support meets the
chart for $a$, where the framed dimension is at least $a$. Its
intersection with the chart is therefore contained in $O_a\times U_b$.

A simple perverse sheaf meeting the chart remains simple there. This follows by restricting its irreducible local system
to a smaller smooth dense open, whose inclusion induces a surjection on fundamental
groups. The product description identifies the constituents supported
there, with shifts and multiplicities, as precisely
$\Q_{O_a}[\dim O_a]\extp\cK_{\framing/a,b}$ pushed forward from this locus.
For each simple perverse constituent $K$ of the second factor,
$\Q_{O_a}[\dim O_a]\extp K$ has a unique simple perverse extension
to $Y_{\framing,d}$ by intermediate extension. This extension is
$s_{a,b*}(\cI_{\framing,a}\extp K)$, since on the chart
$s_{a,b}$ restricts to the inclusion of $O_a\times U_b$. This gives
\eqref{eq:decomp} in every perverse degree.
\end{proof}

\subsection{Cup product by an Euler class}
We now allow arbitrary $d$ and $\framing=(f,h)$ with $f-h=g$.
Recall the bundle $\mathcal E_f$ on $X_{h,d}$ from
\S\ref{sec:frame}. Write
\[ r=f\cdot d,\qquad e_f=c_r(\mathcal E_f)=\prod_i c_{d_i}(\mathcal V_i)^{f_i},\qquad n_d=-\chi(d,d)-g\cdot d. \]
In particular $e_0=1$. The dimension of $X_{h,d}$, when nonempty,
is $\Delta=h\cdot d-\chi(d,d)=n_d+r$.

\begin{prop}[Independence of the framing]\label{prop:stable}
For every pair $\framing=(f,h)$ and every integer $j$ there is an
isomorphism of perverse sheaves on $U_d$
\[ \pH^j\cK_{\framing,d}\simeq \operatorname{im}\bigl(e_f\smile-:\pH^{j-r}\cP_{(0,h),d}\longrightarrow\pH^{j+r}\cP_{(0,h),d}\bigr). \]
In particular, up to isomorphism $\cK_{\framing,d}$ depends only on
$g=f-h$ and $d$.
\end{prop}

\begin{proof}
Abbreviate $i_{\framing,d}$ to $\iota$ and consider the natural map
\begin{equation}\label{eq:forget}
 \iota^!\cP_{\framing,d}\longrightarrow\iota^*\cP_{\framing,d}.
\end{equation}
The image on perverse cohomology in degree $j$ is $\pH^j\cK_{\framing,d}$.
Indeed, on a simple perverse summand supported on $U_d$ the map
is the identity. If the support of a simple perverse sheaf $K$ is not
contained in $U_d$, then $\iota^*K$ has perverse degrees at most $-1$. Indeed, closed
pullback preserves the upper bound zero, and a nonzero
$\pH^0\iota^*K$ would give a quotient of $K$ supported on $U_d$
by adjunction. Dually $\iota^!K$ has perverse degrees at least one.
The induced map on perverse cohomology is therefore zero, even
after a common shift.

The inverse image of $U_d$ is the zero section of $\mathcal E_f$.
Proper base change for the two restrictions and the Thom isomorphism
identify \eqref{eq:forget} with
\[ \cP_{(0,h),d}[-r]\xrightarrow{\ e_f\smile-\ }\cP_{(0,h),d}[r]. \]
Indeed, forgetting supports and restricting the Thom class to
the zero section gives its Euler class.
This proves the image formula.

We show that the image is unchanged up to isomorphism when we add
$k\in\N^n$ to both framings. Let $s=k\cdot d$ and let
$\nu:X_{h,d}\hookrightarrow X_{h+k,d}$ set the extra outgoing maps
to zero. They form a section of $\mathcal E_k^\vee$ on $X_{h+k,d}$
with zero locus $\nu(X_{h,d})$. Near this locus the original
outgoing maps are already costable, so the extra maps are free
coordinates. Thus the section is regular with zero locus of
codimension $s$ when nonempty.

Take the splitting $(0,h)+(0,k)$ in Proposition~\ref{prop:split}.
The torus acts trivially on $U_d$. The closed stratum $a=d$
is precisely $\nu(X_{h,d})$. The splitting of its localization
triangle gives a split surjection for the restriction map
$\nu^*:\cP_{(0,h+k),d}\to\cP_{(0,h),d}[s]$. Duality gives a
split injection for the Gysin map
$\nu_*:\cP_{(0,h),d}[-s]\to\cP_{(0,h+k),d}$. On the direct
images over $U_d$ we therefore have a factorization
\[ \cP_{(0,h+k),d}[-r-s]\xrightarrow{\ \nu^*\ }\cP_{(0,h),d}[-r]\xrightarrow{\ e_f\smile-\ }\cP_{(0,h),d}[r]\xrightarrow{\ \nu_*\ }\cP_{(0,h+k),d}[r+s]. \]
By the projection formula the composite is cup product by
$e_f c_s(\mathcal E_k^\vee)=(-1)^s e_{f+k}$. The two outer maps
remain split on taking perverse cohomology, so the composite has
image isomorphic to that of the middle map. All pairs with the
same difference have a common enlargement. Since the complexes
$\cK_{\framing,d}$ are semisimple, this proves the assertion.
\end{proof}

Denote the common isomorphism class by $\mathbf K_g(d)$.
In particular, $\mathbf K_{-h}(d)=\cP_{(0,h),d}$, and
$\mathbf K_f(d)=0$ for $f\ge0$ and $d\ne0$ by costability.
Also $\mathbf K_g(0)=\Q$ on a point for every $g$.

\section{Geometric multiplication}\label{sec:product}

We lift \eqref{eq:desired} to an isomorphism of complexes under
direct sum of representations. Associativity and triangularity
follow before we take vanishing cycles.

\subsection{Multiplication of the unframed summands}
For a semisimple complex $K$ on $\mathrm{Fix}_d$ or $Y_{\framing,d}$
write $[K]_0$ for the sum on $U_d$ of its shifted simple constituents
supported on $U_d$. For instance $[\cP_{\framing,d}]_0=\mathbf K_{f-h}(d)$.
For complexes $K,K'$ on $U_a,U_b$, respectively, write
$K\odot K'=\sigma_*(K\extp K')$ for direct image under direct
sum. This product is associative and commutative up to isomorphism.

\begin{lem}\label{lem:select}
For semisimple complexes $K_1$ on $Y_{\framing_1,a}$ and $K_2$
on $Y_{\framing_2,b}$ with $a+b=d$, we have
\[ [m_{a,b*}(K_1\extp K_2)]_0\simeq[K_1]_0\odot[K_2]_0. \]
The same holds for addition $\mathrm{Fix}_a\times U_b\to\mathrm{Fix}_d$
of an unframed factor, with $[K_2]_0=K_2$.
\end{lem}
\begin{proof}
The inverse image of $U_d$ is $U_a\times U_b$ in both cases,
since all diagonal path entries must vanish. On this inverse
image the map is $\sigma$.

For a finite map the direct image of an intersection complex is
the intermediate extension of its direct image over a dense smooth
open part of the image of the support. Indeed, finite direct image
is perverse exact and commutes with extension by zero and ordinary
direct image from such an open set. After shrinking the open set
the map on the support is a finite covering. Direct image along a
finite covering preserves semisimplicity of local systems in
characteristic zero, by restriction to a normal subgroup of finite
index and averaging. External products of semisimple local systems
are also semisimple, since the tensor product of two finite-dimensional
semisimple algebras over $\Q$ is semisimple. Thus for each pair of
simple perverse factors every constituent of the direct image has
support equal to the image of the product of their supports.
Exactly the stated pairs contribute.
\end{proof}

For $g_1,g_2\in\Z^n$ choose $\framing_i=(f_i,h_i)$ with $f_i-h_i=g_i$
and let $\framing=\framing_1+\framing_2=(f,h)$. For $f,h\ge c$
consider the semisimple complex on $U_c$
\begin{equation}\label{eq:ncomplex}
 \mathbf N_{g_1,g_2}(c)=[\Hyp_c\cI_{\framing,c}]_0,
\end{equation}
where $\Hyp_c$ uses this splitting. Semisimplicity follows from
Proposition~\ref{prop:split} since $\cI_{\framing,c}$ is a summand of
$\cP_{\framing,c}$. Only the total framing must satisfy the two
inequalities.

\begin{thm}[Geometric multiplication]\label{thm:geomproduct}
The isomorphism class of \eqref{eq:ncomplex} is independent
of the chosen framings. On $U_d$ we have
\begin{equation}\label{eq:sheafproduct}
 \begin{aligned}
 &\bigoplus_{a+b=d}
   \bigl(\mathbf K_{g_1}(a)\odot\mathbf K_{g_2}(b)\bigr)[k_{g_1,g_2}(a,b)]\\
 &\hspace{22mm}\simeq
 \bigoplus_{c+e=d}\mathbf N_{g_1,g_2}(c)\odot\mathbf K_{g_1+g_2-cB}(e).
 \end{aligned}
\end{equation}
These statements hold for every finite quiver without loops or
two-cycles, whether or not it admits a reddening sequence.
\end{thm}

\begin{proof}
Choose the framings with $f,h\ge d$. Compute
$[\Hyp_d\cP_{\framing,d}]_0$ in two ways. First split the framing
as in \eqref{eq:split}. Lemma~\ref{lem:select} and
Proposition~\ref{prop:stable} give the left side of
\eqref{eq:sheafproduct}.

Alternatively, apply $\Hyp_d$ to the decomposition of
Proposition~\ref{prop:decomp}.
On the source of $s_{c,e}$ the torus acts through the first factor.
The inverse image of $Y_d^+$ is $Y_c^+\times U_e$, since addition
of an unframed representation does not change any framed path entry.
The limit map there is the product of the limit map on $Y_c^+$
and the identity, followed by addition
$\mathrm{Fix}_c\times U_e\to\mathrm{Fix}_d$. By proper base
change we obtain the finite direct image of
$\Hyp_c\cI_{\framing,c}\extp\cK_{\framing/c,e}$ for each pair
$c,e$. Both factors are semisimple. By Lemma~\ref{lem:select},
applying $[-]_0$ gives the sum of
$[\Hyp_c\cI_{\framing,c}]_0\odot\cK_{\framing/c,e}$.
The two vectors in $\framing/c$ have difference $g_1+g_2-cB$.
This proves \eqref{eq:sheafproduct} for the chosen framings.

The same identity holds in every displacement bounded by $d$.
Since $\mathbf K_g(0)=\Q$ on a point, the term for $c=d$ is
$\mathbf N_{g_1,g_2}(d)$. The other terms on the right are
independent of the framings by induction on $|d|$. We can cancel
common summands by comparing multiplicities of simple perverse
sheaves in each degree. This proves independence.
\end{proof}

In the associativity formula, the shifts record the normalization
by the leading monomial.

\begin{cor}\label{cor:assoc}
For $g_1,g_2,g_3\in\Z^n$ there is an isomorphism on $U_d$
\begin{align*}
 &\bigoplus_{a+b=d}
  \bigl(\mathbf N_{g_1,g_2}(a)\odot
        \mathbf N_{g_1+g_2-aB,g_3}(b)\bigr)[-g_3\cdot a]\\
 &\hspace{8mm}\simeq\bigoplus_{a+b=d}
  \bigl(\mathbf N_{g_2,g_3}(a)\odot
        \mathbf N_{g_1,g_2+g_3-aB}(b)\bigr)[g_1\cdot a].
\end{align*}
Furthermore, Verdier duality interchanges $\mathbf N_{g_1,g_2}(d)$
and $\mathbf N_{g_2,g_1}(d)$.
\end{cor}
\begin{proof}
Form the triple product of the $\mathbf K_{g_i}$ using the left
side of \eqref{eq:sheafproduct}. Both parenthesizations have
the same shifts by bilinearity of \eqref{eq:power} in $(g,a)$
and $(g',b)$. Apply \eqref{eq:sheafproduct} twice in each order.
When the first two factors contribute displacement $a$ to
$\mathbf N_{g_1,g_2}$, the remaining shift is determined by
\[ k_{g_1+g_2,g_3}(a+e,c)=-g_3\cdot a+k_{g_1+g_2-aB,g_3}(e,c). \]
For the last two factors the analogous extra shift is $g_1\cdot a$.
Write $A(r)$ and $A'(r)$ for the two sides of the proposed
isomorphism in displacement $r$, and let $g=g_1+g_2+g_3$.
The two computations give
\[ \bigoplus_{r+e=d}A(r)\odot\mathbf K_{g-rB}(e)\simeq \bigoplus_{r+e=d}A'(r)\odot\mathbf K_{g-rB}(e). \]
Cancel the terms with $e\ne0$ by induction on $|d|$.
Since $\mathbf K_{g-dB}(0)$ is the unit, we get $A(d)\simeq A'(d)$.
For duality, dualize \eqref{eq:sheafproduct} and interchange the
factors. The $\mathbf K$ are self-dual, $\sigma$ is proper and
$k_{g_1,g_2}(a,b)=-k_{g_2,g_1}(b,a)$. The same cancellation proves
the last assertion.
\end{proof}

Theorem~\ref{thm:geomproduct} and Corollary~\ref{cor:assoc}
prove Theorem~\ref{thm:productIntro}.

\subsection{Triangularity}
\begin{lem}\label{lem:strict}
Let $f,t,h\in\N^n$, $x\in\Z^n$ and $0\ne c\in\N^n$.
The complexes $\mathbf N_{f,x}(c)$ and $\mathbf N_{x,-h}(c)$
have strictly negative perverse degrees. Moreover,
\[ \mathbf N_{f,t}(c)=\mathbf N_{-t,-h}(c)=\mathbf N_{x,0}(c)=\mathbf N_{0,x}(c)=0. \]
If $f,h\ge c$, then
$\mathbf N_{f,-h}(c)\simeq i_{\framing,c}^*\cI_{\framing,c}$
for $\framing=(f,h)$.
\end{lem}
\begin{proof}
In \eqref{eq:ncomplex} choose the first framing to be $(f,0)$
or the second to be $(0,h)$, respectively, making the other
framing large enough. There are no positive-weight path entries.
Thus $\Hyp_c$ is ordinary pullback to the fixed locus. The
pullback of $\cI_{\framing,c}$ has perverse degrees at most zero.
A degree-zero summand supported on $U_c$ would, by adjunction,
give a quotient of the simple perverse sheaf $\cI_{\framing,c}$
supported on this proper closed subset. When $f,h\ge c$ the
splitting $(f,0)+(0,h)$ has fixed locus $U_c$, giving the claimed
restriction.

The vanishing of $\mathbf N_{f,t}(c)$ follows from
\eqref{eq:sheafproduct} since $\mathbf K_f$ and $\mathbf K_t$
vanish away from displacement zero. For negative degrees, $\mathbf K_{-t}(a)=\cP_{(0,t),a}$, and similarly for
$h$ and $t+h$. By \eqref{eq:split} the left side of
\eqref{eq:sheafproduct} is already $\mathbf K_{-t-h}(c)$,
since the torus acts trivially on $U_c$. This is precisely
the term for displacement zero of $\mathbf N$ on the right.
Cancellation proves the assertion. The same unit argument gives
$\mathbf N_{x,0}(c)=\mathbf N_{0,x}(c)=0$ for $c\ne0$.
\end{proof}

\section{Positive bases associated with Jacobi-finite potentials}\label{sec:potential}

Let $t$ be a skew-symmetric seed with mutable quiver $Q$ and
$D=I_n$. In this section $Q$ need not admit a reddening sequence.
Fix an algebraic potential $W$ whose completed Jacobian algebra
$\mathcal A$ is finite dimensional. We construct a positive basis
of a subalgebra $\cU^W\subseteq\cU$ and reduce mutation invariance
to the comparison of one element in adjacent seeds.

\subsection{Finite support}
Write $\ev_d^W$ for evaluation with $W$ as in \S\ref{sec:cycles} and set
\[ b_g^W(d)=\ev_d^W(\mathbf K_g(d)),\qquad C_h^W(d)=b_{-h}^W(d)=\ev_d^W(\cP_{(0,h),d}). \]
Write $\mathfrak m$ for the arrow ideal. Its image in $\mathcal A$
is the radical, so the closed Jacobian ideal contains
$\mathfrak m^L$ for some $L\ge1$. For $h\in\N^n$ let
$\mathcal J_h$ be the injective $\mathcal A$-module with socle
dimension vector $h$. At $i$ its space is
$\bigoplus_j\Hom_\C(\mathcal A(i,j),\C^{h_j})$, where
$\mathcal A(i,j)$ is the space of paths from $i$ to $j$ modulo
the relations. Write $\operatorname{Gr}_d(V)$ for the
\emph{quiver Grassmannian} of submodules of dimension vector $d$
in a module $V$. It is the closed subscheme of the product of
Grassmannians defined by preservation of the subspaces under
the arrows.

\begin{lem}\label{lem:finsupport}
The nilpotent part of the critical scheme of $w_d\pi_h$ on
$X_{h,d}$ is open and closed in that scheme and is isomorphic
to $\operatorname{Gr}_d(\mathcal J_h)$. The vanishing cycles
of $\cP_{(0,h),d}$ satisfy the support condition of
\eqref{eq:normal}. For $g=f-h$, $b_g^W(d)$ is bar invariant
and vanishes unless $d\le\dim\mathcal J_h$ coordinatewise.
\end{lem}
\begin{proof}
On the costable locus before taking the free quotient, the critical
equations are $\partial_a W(x)=0$ for the arrows $a$. We claim that
on this scheme all paths of length $L$ vanish in a neighborhood of
the nilpotent locus. Indeed, modulo $\mathfrak m^{L+1}$ each path
of length $L$ belongs to the ideal generated by the cyclic
derivatives of $W$. Thus, modulo the ordinary ideal of these
derivatives in $\C Q$, each such path is a finite linear combination
of paths of length at least $L+1$. Factor each longer path into
its first $L$ arrows and a nonempty suffix. The tuple $P(x)$ of
maps along paths of length $L$ satisfies $P(x)=T(x)P(x)$, where
the entries of $T(x)$ act by composition with linear combinations
of nonempty paths. At a nilpotent representation $T(x)$ is nilpotent
since each power involves paths at least as long as the exponent.
Hence $1-T(x)$ is invertible in a neighborhood of that locus.
This proves the claim scheme-theoretically.

Imposing the length $L$ equations on the critical scheme gives
exactly the relations of $\mathcal A$, since modulo $\mathfrak m^L$
the closed and ordinary Jacobian ideals have the same image.
This defines a closed subscheme which is also open by the claim.

The framing defines a module map to $\mathcal J_h$ whose components
are $J_jx_p$ for paths $p:i\to j$. The map is injective precisely
when the pair is costable. Conversely evaluation on the trivial
paths recovers the framing. These constructions in families
identify the quotient with $\operatorname{Gr}_d(\mathcal J_h)$.

The remaining critical locus has closed image under $\pi_h$
disjoint from $0_d$. By proper base change the vanishing cycles
of $\cP_{(0,h),d}$ near $0_d$ are supported at most at $0_d$.
Their stalk is the hypercohomology on the Grassmannian of
$\cyc_{w_d\pi_h}\Q_{X_{h,d}}[\dim X_{h,d}]$ restricted from
$X_{h,d}$, with value zero if the space is empty. Now $\mathbf K_g(d)$ is
self-dual and a summand of $\cP_{(0,h),d}[f\cdot d]$ by
\eqref{eq:zero}. The claims follow from \eqref{eq:normal}.
\end{proof}

For $p$ with mutable part $g$ we can therefore define
\[ L_p^W=\sum_d b_g^W(d)X^{p-dE},\qquad I_h^W=L_{(-h,0)}^W. \]
We include the seed in the notation $L_{p,t}^W$ and $I_{h,t}^W$
when comparing seeds. These polynomials are pointed, since
$\mathbf K_g(0)=\Q$,
and $L_p^W=X^p$ for $g\ge0$ by costability.

\subsection{Laurent expansions in adjacent seeds}
We first expand $L_p^W$ in an adjacent seed without mutating $W$.

\begin{lem}\label{lem:adjacent}
Each $L_p^W$ is pointed and Laurent positive in the initial seed
and every adjacent seed, with degrees related by tropical mutation.
In particular $L_p^W\in\cU$.
\end{lem}

\begin{proof}

\emph{Eliminating a vertex.}
Take $f=[g]_+$ and $h=[-g]_+$. Fix a mutable vertex $i$
and a \emph{transverse displacement} $\delta$, meaning
$\delta\in\N^n$ and $\delta_i=0$. Write $d=\delta+k e_i$ and let $b_k$ be the
coefficient of $X^{p-dE}$ in $L_p^W$. The incoming and outgoing spaces $P,S$ at $i$ include
the framing and have one summand for each incident arrow.
Their dimensions are
\[ a=f_i+\sum_{j\to i}\delta_j,\qquad b=h_i+\sum_{i\to j}\delta_j. \]
The $i$th exponent of $X^{p-dE}$ is $a-b$. The maps incident with $i$ form
$P\xrightarrow{A}\C^k\xrightarrow{B_0}S$.
Costability forces $B_0$ to be injective, so $b_k=0$ for $k>b$.
After quotienting by $\GL_k$, these data amount to a matrix
$F=B_0A$ and a $k$-plane $T\subset S$ containing its image.

Replace every path of length two through $i$ by an arrow whose map
is the corresponding component of $F$, then delete $i$.
The framing vertex may be the first or last vertex of such a path.
No loop occurs since $f_i h_i=0$ and $Q$ has no two-cycles.
For injective $B_0$,
costability is equivalent to costability after deletion.
Indeed, a nonzero subrepresentation in the kernel of the framing
restricts to a nonzero one after deletion. Conversely such a
subrepresentation extends by taking at $i$ the sum of its
incoming images.

Let $X'$ and $Y'$ be the costable and affine quotients after
deletion. The induced map $Y_{\framing,d}\to Y'$ is a closed
embedding, since all trace and framed path generators factor
through the new data. The inverse image of the unframed locus
of $Y'$ is $U_d$. The origins correspond, and the trace of $W$
is the restriction of a single function on $Y'$ obtained by
contracting the paths through $i$. The original projective map,
followed by the embedding, thus factors through $X'\to Y'$.
The first map forgets $T$. Both $Y'$ and its unframed locus
are independent of $k$.

\smallskip\noindent\emph{The Grassmannian fibers.}
Write $P_{b,k}(q)$ for the Gaussian binomial, the Poincar\'e
polynomial of $\operatorname{Gr}(k,b)$ with $q$ recording degree
two, and set $H_{b,k}=v^{-k(b-k)}P_{b,k}(v^2)$. We take
both polynomials to be zero for $k\notin[0,b]$. Suppose $a\le b$. We claim that there are
$D_r\in\N[v^{\pm1}]$ such that
\begin{equation}\label{eq:adjfactor}
 b_k=\sum_{r=0}^a D_r H_{b-a,k-r}.
\end{equation}

For $0\le k\le b$ consider the incidence map $(F,T)\mapsto F$ on the space
of all $b$-by-$a$ matrices. Its source is smooth of dimension
$k(a+b-k)$. By the decomposition theorem the direct image of
the shifted constant sheaf is a sum of shifted intersection
complexes of the loci of rank at most $r$. Indeed, the rank strata
are orbits of the two general linear groups, and over each
stratum the fibers form a Grassmann bundle with connected
structure group. Thus the cohomology local systems are constant. The graded multiplicity of
the complex for rank $r$, counting a shift $[j]$ by $v^{-j}$,
is $H_{b-a,k-r}$.

To check this, resolve the rank at most $r$ locus by choosing an
$(a-r)$-plane $U\subset P$ in the kernel. This resolution is small since,
over rank $s<r$, twice the fiber dimension is
$2(a-r)(r-s)<(r-s)(a+b-r-s)$, the codimension of the stratum.
The shifted direct image is therefore the intersection complex
\cite{BBD}. Its fiber calculation involves
$\operatorname{Gr}(a-r,a-s)$, whereas the original incidence
map has fiber $\operatorname{Gr}(k-s,b-s)$ over rank $s\le k$
and empty fiber for $s>k$.
After accounting for the dimension shifts the asserted
multiplicities give the identity
\[ P_{b-s,k-s}(q)=\sum_{r=s}^a q^{(k-r)(a-r)}P_{a-s,r-s}(q)P_{b-a,k-r}(q), \]
where terms with $r>k$ are omitted. This follows by stratifying
the $(k-s)$-planes by the dimension $r-s$ of their intersection
with a fixed $(a-s)$-plane. The remaining choices form an affine
bundle of rank $(k-r)(a-r)$ over the product of Grassmannians.
The stalk equations determine the multiplicities by descending
rank.

Taking the product with the other arrow spaces and restricting
to the costable open set preserves this calculation. It descends
to $X'$ with the same multiplicities. Indeed, before quotienting
the rank strata are open subsets of products with matrix rank
strata. On each nonempty stratum the multiplicity local systems
are constant, and remain so on the quotient since the principal
bundle has connected fibers. The smooth pullback shift is the
same for every $k$. Push forward to $Y'$, take the summands
supported on the unframed locus, and evaluate vanishing cycles
at the origin. Each operation is additive on direct sums.
The resulting graded dimensions for the rank $r$ intersection
complexes are the $D_r$ in \eqref{eq:adjfactor}. The left side
is $b_k$ by the closed embedding above and proper base change.

In particular, when $f=0$ and $h_i=0$, there are no incoming
framing maps and the entire affine quotient is unframed. In this
case $D_r$ is the graded dimension of the vanishing-cycle
cohomology on the nilpotent fiber of the kernel resolution
$U\subset\ker F$. The resolution here includes all remaining arrows and the
quotient by changes of bases. Its map to $Y'$ is proper,
being the composite of a Grassmannian incidence map with the
projective map $X'\to Y'$. We shift the constant sheaf by
the dimension of the smooth source.

\smallskip\noindent\emph{Exchange.}
For $m\ge0$ set $Q_m(x)=\sum_{j=0}^m H_{m,j}x^j$.
By the quantum binomial theorem,
$Q_m(x)=\prod_{j=0}^{m-1}(1+u^{m-1-2j}x)$.
Let $x,y$ record the displacement at $i$ before and after mutation,
measured from the respective tropical degrees. On the line at
$\delta$ the exponent and shift in \cite[Lemma~2.1]{FL} are $a-b$
and $[-g_i]_++\sum_{j\ne i}\delta_j[B_{ji}]_+=b$.
For $a\le b$ the lemma sends $x^rQ_{b-a}(x)$ to $y^{a-r}$.
Thus \eqref{eq:adjfactor} gives $\sum_{r=0}^aD_r y^{a-r}$.
For $a>b$ it sends $x^k$ to $y^{b-k}Q_{a-b}(y)$ for $0\le k\le b$.
Both expansions are quantum positive. At $\delta=0$ we have
$\min(a,b)=0$ and $b_0=1$, so the new constant term is one.
This proves pointedness and positivity. Membership in $\cU$
follows from \cite[Theorem~5.1]{BZ}.
\end{proof}

\subsection{Multiplication and reconstruction}\label{sec:reconstruct}
For degrees $p,q$ with mutable parts $g,g'$, Theorem~\ref{thm:geomproduct}
gives
\begin{equation}\label{eq:Wproduct}
 [L_{p,t}^W L_{q,t}^W]=\sum_c \ev_c^W\bigl(\mathbf N_{g,g'}(c)\bigr)L^W_{p+q-cE,t}.
\end{equation}
To see this, apply $\ev_d^W$ to \eqref{eq:sheafproduct} and
use \eqref{eq:TS}. The two sides give the Laurent coefficients
at displacement $d$ in \eqref{eq:Wproduct}. The term $c=d$
on the right contributes
$\ev_d^W(\mathbf N_{g,g'}(d))$, since $b_x^W(0)=1$.
By positivity it vanishes unless $d=a+b$ with
$b_g^W(a)b_{g'}^W(b)\ne0$. Thus the sum is finite by
Lemma~\ref{lem:finsupport}. Since $L_0^W=1$ and pointedness gives
linear independence, the $L_{p,t}^W$ form a bar-invariant basis
of a subalgebra $\cU^W\subseteq\cU$ with quantum positive
structure constants.

The complexes $\mathbf N_{g,g'}(d)$ satisfy the support condition
of \eqref{eq:normal}. Indeed, by \eqref{eq:sheafproduct} they are
summands of sums of shifts of $\mathbf K_g(a)\odot\mathbf K_{g'}(b)$.
Choose $h,h'\in\N^n$ with $g+h,g'+h'\ge0$. By \eqref{eq:zero}
and \eqref{eq:split} for $(0,h)+(0,h')$, each such product
occurs up to shift in $\cP_{(0,h+h'),d}$, since the torus acts
trivially on $U_d$. Now apply Lemma~\ref{lem:finsupport}.

Fei and Liu \cite[\S2.3]{FL} recover the global cluster basis
from $I_{\mathbf1}$, where $\mathbf1=(1,\ldots,1)$. To allow
zero coordinates we use restriction. For a set $S$ of mutable
vertices let $t_S$ be obtained by freezing outside $S$, retaining
all $m$ coordinates. Write $Q_S$ for the full subquiver and $W_S$
for the sum of cycles of $W$ supported on $S$. Its Jacobian
algebra is the quotient of $\mathcal A$ by the vertex idempotents
outside $S$, hence is finite dimensional.

\begin{lem}[Triangular reconstruction]\label{lem:reconstruct}
Let $H\in\N^n$ and $J=\{j:H_j=0\}$. Fix $p$ and write
$q=p+k(H,0)$. For all sufficiently large integers $k$ we have
\begin{equation}\label{eq:reconstruct}
 T_{p,k}=[L_{q,t_J}^{W_J}(I_{H,t}^W)^k]
 =L_{p,t}^W+\sum_{a\ne0}t_{p,k}(a)L_{p-aE,t}^W,
 \qquad t_{p,k}(a)\in u\N[u].
\end{equation}
Thus $I_{H,t}^W$ and the family on $t_J$ determine the entire
basis. More precisely, for fixed $d$ the coefficients
$b_g^W(a)$ for all $g$ and $a\le d$ are determined by
\[ C_H^W(b)\quad(b\le d),\qquad C_{\mathbf1}^W(b)\quad(b\le d,\ \operatorname{supp}b\subseteq J). \]
\end{lem}

\begin{proof}
Keeping the terms of $L_{p,t}^W$ with displacement supported
on $S$ gives $L_{p,t_S}^{W_S}$. Indeed, all arrows outside
$Q_S$ act by zero, so the costable quotient, trace function and
Euler class in Proposition~\ref{prop:stable} are unchanged by
restriction. For $S=\varnothing$ only $X_t^p$ remains.

Write $g=f-h$ with $f,h\in\N^n$. For $q$ use the framing
$(f+kH,h)$. By Lemma~\ref{lem:finsupport} the displacements $b$
are bounded by $\dim\mathcal J_h$ independently of $k$. If
$H\cdot b>0$, then for large $k$ the rank $(f+kH)\cdot b$
exceeds $\dim X_{h,b}=h\cdot b-\chi(b,b)$ whenever $X_{h,b}$
is nonempty. Thus $e_{f+kH}=0$ there. Proposition~\ref{prop:stable}
and restriction give $L_{q,t}^W=L_{q,t_J}^{W_J}$ for $k\gg0$.

By Lemma~\ref{lem:strict} there are no lower terms in products
of two elements of nonpositive mutable degree. Thus
$(I_{H,t}^W)^k=I_{kH,t}^W$, since proportional degrees pair to
zero. The same lemma and \eqref{eq:normal} give
$\ev_a^W(\mathbf N_{x,-kH}(a))\in u\N[u]$ for $a\ne0$.
Now \eqref{eq:Wproduct} gives \eqref{eq:reconstruct}, and
uniqueness in \S\ref{sec:unique} gives the reconstruction.

For displacements at most $d$, the recursion uses only terms of
displacement $b\le d$ in $T_{p-aE,k}$ with $0\le a\le d$.
The same dimension argument works for any $k\in\N$ satisfying
\[ kH\cdot b>-\chi(b,b)-(g-aB)\cdot b\qquad(0\le a,b\le d,\ H\cdot b>0). \]
Since displacements add, we need only $C_H^W(b)$ for $b\le d$
in the second factor. In the first we may restrict further to
$K=J\cap\operatorname{supp}d$. Repeat the calculation on $t_K$
with framing $\mathbf1$. Its zero set is empty, so the first
factor there is a monomial. By restriction the second uses just
the indicated coefficients of $I_{\mathbf1,t}^W$.
\end{proof}

\subsection{Simultaneous mutation of the seed and potential}\label{sec:mutation}

A \emph{right equivalence} is a continuous change of arrows in
the completed path algebra fixing the vertex idempotents and
identifying the potentials up to cyclic equivalence. At a vertex
$i$ the \emph{premutation} keeps the arrows away from $i$, adds a
composite arrow for each path of length two through $i$ and
reverses the arrows incident with $i$. Its potential consists of
$W$ with the passages through $i$ contracted, together with the
triangles formed by each composite and the two reversed arrows.
For a single path through $i$ the change is as follows.
\[
\begin{tikzpicture}[quiver]
  \node[vertex] (j) at (-1.40,0) {$j$};
  \node[vertex] (i) at (0,0) {$i$};
  \node[vertex] (k) at (1.40,0) {$k$};
  \draw[qarrow] (j) -- node[arrowlabel,above=2pt] {$\alpha$} (i);
  \draw[qarrow] (i) -- node[arrowlabel,above=2pt] {$\beta$} (k);
\end{tikzpicture}
\quad\xrightarrow{\ \text{premutation at }i\ }\quad
\begin{tikzpicture}[quiver]
  \node[vertex] (j) at (-1.40,0) {$j$};
  \node[vertex] (i) at (0,1.14) {$i$};
  \node[vertex] (k) at (1.40,0) {$k$};
  \draw[qarrow] (i) -- node[arrowlabel,above left=.5pt] {$\alpha^*$} (j);
  \draw[qarrow] (k) -- node[arrowlabel,above right=.5pt] {$\beta^*$} (i);
  \draw[qarrow] (j) -- node[arrowlabel,below=2pt] {$[\beta\alpha]$} (k);
\end{tikzpicture}
\]
Reduction splits off pairs of opposite arrows with their quadratic
potential up to right equivalence \cite[\S\S4--5]{DWZ}.
A mutation is \emph{admissible} if the reduced quiver has no
two-cycles. A sequence is admissible for $W$ if every step is
admissible. We call $W$ \emph{nondegenerate} if all sequences
are admissible.

Write $t'=\mu_i t$ and $p'$ for the tropical mutation of $p$.
At an admissible step let $W'$ be any algebraic representative
of the reduced potential. Such a representative exists because
premutation and reduction preserve Jacobi-finiteness \cite[Propositions~4.5, 6.4 and
Corollary~6.6]{DWZ}. By finite determinacy
\cite[Theorem~3.16]{HZ} a sufficiently long truncation of the
reduced potential is right equivalent to it.

\begin{thm}[Mutation invariance]\label{thm:finitefamily}
For each admissible mutation the bases for $(t,W)$ and $(t',W')$
agree in the common skew field at corresponding tropical points,
\begin{equation}\label{eq:covariance}
 L_{p,t}^W=L_{p',t'}^{W'} .
\end{equation}
If $W$ is nondegenerate, the basis contains all localized cluster
monomials and is Laurent positive in every seed.
\end{thm}
\begin{proof}
Take $H=\mathbf1-e_i$. We first reduce \eqref{eq:covariance} to
\begin{equation}\label{eq:commonout}
 I_{H,t}^W=I_{H,t'}^{W'} .
\end{equation}
Apply Lemma~\ref{lem:reconstruct} in both seeds with the same
large $k$. Tropical mutation sends $q=p+k(H,0)$ to
$q'=p'+k(H,0)$. Since $J=\{i\}$, the first factors agree,
\[ L^0_{q,t_J}=L^0_{q',t'_J}=\begin{cases} X_t^q & p_i\ge0,\\ X_{t'}^{q'} & p_i<0. \end{cases} \]
Indeed, in rank one the exchange calculation in the proof of
Lemma~\ref{lem:adjacent} has only $\delta=0$. On the side with
nonpositive exponent at $i$ we have $a=0$, so the polynomial
after exchange is $D_0=1$.

Assume \eqref{eq:commonout}. The unnormalized products in
\eqref{eq:reconstruct} coincide. In $t$ each term of the
expansion from $t'$ is Laurent positive and pointed by
Lemma~\ref{lem:adjacent}, and $L_{p',t'}^{W'}$ has degree $p$.
Positivity forces every other leading monomial to occur in
the product, hence to have degree $\preceq_t p$. The inequality
is strict by bijectivity of tropical mutation. Comparing the
coefficients of $X_t^p$ gives the same normalization. After reindexing by
inverse tropical mutation, both expansions are triangular in $t$.
Uniqueness in \S\ref{sec:unique} proves \eqref{eq:covariance}.

\smallskip\noindent\emph{Right equivalence and reduction.}
We show that the outgoing coefficients $C_h^{W'}(d)$ can be
computed before reduction. The critical scheme argument of
Lemma~\ref{lem:finsupport} also works with opposite arrows.

First, the outgoing coefficients depend only on the right
equivalence class. Let $\mathfrak b$ denote the ideal of
the critical scheme near its nilpotent part in the smooth
costable quotient. We use the theorem of Brav, Bussi, Dupont,
Joyce and Szendr\H{o}i \cite[Theorem~4.2]{BBDJS}.
The scheme defined by $\mathfrak b^3$, with the trace function restricted
to it, determines the perverse sheaf of vanishing cycles.
On the principal bundle of bases all paths of length $L$ have
entries in the pullback of $\mathfrak b$ by the proof of
Lemma~\ref{lem:finsupport}. Thus paths of length $3L$ vanish
on this thickening. Take $L$ large enough for both potentials.

A right equivalence and its inverse can consequently be evaluated
there by finite substitution. They identify the Jacobian ideals
by \cite[Proposition~3.7]{DWZ}. Since the entries of the cyclic
derivatives generate the critical ideals before the free quotient,
substitution carries the cube of either ideal to zero on the
other thickening. The substitutions are inverse, preserve traces
of the potentials and preserve costability on nilpotent points,
since the same subspaces are stable under both sets of arrows.
They fix the framing and commute with changes of bases, so they
descend to the required isomorphism of thickenings.

Second, adding a trivial pair of arrows adds two dual bundles
of matrices and the trace of their product to the function.
Both matrices vanish at critical points. Near these points we may
therefore work on the open set where the remaining maps are
costable. For a vector bundle $E_0$ and its dual, adding the
pairing on $E_0\oplus E_0^\vee$ preserves vanishing cycles
normalized by the dimension of the smooth source
\cite[Theorem~5.4]{BBDJS}. The orientation double cover in that
theorem is trivial here, since dual changes of bases have
determinant product one. This proves the assertion about reduction
by the splitting theorem \cite[Theorem~4.6]{DWZ}.

\smallskip\noindent\emph{The framing $\mathbf1-e_i$.}
Compare the expansions at each transverse displacement $\delta$
as in Lemma~\ref{lem:adjacent}, with $f=0$ and $h=H$. Mutation interchanges
$a,b$, so we may assume $a\le b$ by involutivity
\cite[Theorem~5.7]{DWZ} and invariance under right equivalence.
By the exchange calculation it suffices to prove
\[ D_r=C_H^{W'}\bigl(\delta+(a-r)e_i\bigr)\qquad(0\le r\le a). \]
Larger $i$-displacements on the right vanish by injectivity of the
outgoing map at $i$ in the premutation.

Write $x$ for the surviving arrows and the outgoing framing away
from $i$, and $\varphi(x,F)$ for the trace of the contracted
potential. The kernel resolution computing $D_r$ has data
\[ (x,F,U),\qquad F:P\to S,\qquad U\subset\ker F,\qquad \dim U=a-r, \]
with $(x,F)$ costable, modulo changes of bases away from $i$.
In the premutation, identify the space at $i$ with the image $U$
of the outgoing injection into $P$. Write $\iota:U\hookrightarrow P$
for the inclusion and $G:S\to U$ for the incoming map. The
data are now $(x,F,U,G)$, with $F$ unrestricted and
$(x,F,\iota G)$ costable. The trace of the premutated potential is
\[ \varphi(x,F)+\operatorname{tr}(F\iota G). \]
The critical equations in $G,F$ give $F\iota=0$ and
$\iota G=-\partial_F\varphi$, using the trace pairing.
The blocks of this derivative are sums of maps along nonempty
paths in $(x,F)$, since contraction creates no loops. Thus at
critical points costability and nilpotence can both be tested on
$(x,F)$. Indeed, adjoining such path maps changes neither
condition, and contracting passages through $i$ preserves
nilpotence in both directions.

To compare the functions globally, adjoin on both sides a
retraction $\rho:P\to U$ of $\iota$. These choices form affine
bundles of the same relative dimension $r(a-r)$. Smooth pullback
of normalized vanishing cycles adds the same shift on both sides.
Pullback along an affine bundle preserves ordinary hypercohomology,
also over the nilpotent critical locus. Indeed,
$R\pi_*\pi^*K\simeq K$ for such a bundle $\pi$ by the compactly
supported bundle formula and duality.

Set $V=F\iota$ and $F_0=F-V\rho$, so that $F_0\iota=0$.
Restrict to the open set where $(x,F_0)$ is costable, which
contains the critical locus. We have
\[ \varphi(x,F_0+V\rho)=\varphi(x,F_0)+\operatorname{tr}(V\Psi),\qquad \Psi=\int_0^1\rho\,\partial_F\varphi(x,F_0+tV\rho)\,dt . \]
The integral is polynomial and commutes with changes of bases.
In the new variable $G'=G+\Psi$ the function is therefore
$\varphi(x,F_0)+\operatorname{tr}(VG')$. The open set in the
bundle of these two variables contains its zero section, since
costability of $(x,F_0)$ persists after adjoining extra arrows.
The pairing cancels as above. On the critical locus $V=G'=0$,
and nilpotence is exactly nilpotence of $(x,F_0)$. We obtain
the same graded cohomology on the two nilpotent critical loci,
proving \eqref{eq:commonout} and hence \eqref{eq:covariance}.

For nondegenerate $W$ we may iterate \eqref{eq:covariance}
along any mutation sequence. In each seed all Laurent coefficients
are nonnegative and the elements of nonnegative mutable degree
are precisely the localized monomials of that seed.
\end{proof}

Thus for nondegenerate $W$ the family spans $\cU$ whenever the
localized cluster algebra equals $\cU$. The general spanning
question remains open.

Let $H\in\N^n$ and $J=\{j:H_j=0\}$. Consider a path from $s$
to $t$ mutating only in $J$. Suppose the path carries a Jacobi-finite
algebraic potential $V$ to $U$ by admissible mutations and
$U$ and $W$ give the same family on $J$. Since the path fixes
$(-H,0)$, \eqref{eq:covariance} and Lemma~\ref{lem:reconstruct} show
that the families for $(s,V)$ and $(t,W)$ agree at every
tropical point if and only if $I_{H,s}^V=I_{H,t}^W$.

\smallskip\noindent\emph{Other compatible forms.}
The componentwise substitution of \cite[Corollary~2.6]{FL}
also works without reddening. Indeed, $W$ is a sum over connected
components, the costable quotients and maps are products, and
the unframed summands are external products. Thus Thom--Sebastiani
factors $b_g^W(d)$ over the components. Since $BD=DB$, the
$\kappa_i$ have a common value $\kappa_\alpha$ on each component
$\alpha$. Replacing $v$ there by $v^{\kappa_\alpha}$ gives the
product formula by \eqref{eq:power} with the weights of
\S\ref{sec:weight}, and \eqref{eq:covariance} by the quantum
binomial formula \cite[Lemma~2.1]{FL}.

\subsection{Dependence on the potential}\label{sec:dependence}
Without reddening a single quiver can give infinitely many
distinct families.
\[
\begin{tikzpicture}[quiver,scale=.89]
  \qtriangle
  \qdouble{1}{2}
  \qdouble{2}{3}
  \qdouble{3}{1}
  \node at (0,-1.57) {Once-punctured torus};
\end{tikzpicture}
\hspace{1.1cm}
\begin{tikzpicture}[quiver,scale=.89]
  \qtriangle
  \qdouble{1}{2}
  \qdouble{2}{3}
  \qdouble{3}{1}
  \node[vertex] (0) at (-1.32,1.43) {$0$};
  \draw[qarrow] (0) -- (1);
  \node at (0,-1.57) {With a source};
\end{tikzpicture}
\hspace{1.1cm}
\begin{tikzpicture}[quiver,scale=.89]
  \qtriangle
  \qtriple{1}{2}
  \qtriple{2}{3}
  \qtriple{3}{1}
  \node at (0,-1.57) {Speyer's quiver};
\end{tikzpicture}
\]
For the quiver on the left Geuenich, Labardini-Fragoso and Miranda-Olvera
\cite[Theorem~3.1 and Proposition~3.3]{GLM} construct
nondegenerate algebraic potentials with finite-dimensional
Jacobian algebras of arbitrarily large dimension. For $h=(1,1,1)$ we have
\[ \max\{|d|:C_h^W(d)\ne0\}=\dim_\C\mathcal A. \]
Indeed, $\mathcal J_h$ is dual to the regular module.
Lemma~\ref{lem:finsupport} gives the upper bound. At
$d=\dim\mathcal J_h$ the Grassmannian is a reduced point, so
the Hessian has zero kernel there. This isolated nondegenerate
critical point contributes one in degree zero. Thus $I_h^W$
distinguishes infinitely many families. So does each $I_{e_i,t}^W$,
since deleting vertex $i$ leaves an acyclic quiver and the
restricted potential in Lemma~\ref{lem:reconstruct} is zero.

Adjoining the source $0$ preserves Jacobi-finiteness and the
families remain distinct by restriction. Yet for $H=e_0$
costability forces all old vertex spaces to vanish, giving
$I_{H,t}^W=X_t^{(-H,0)}+X_t^{(-H,0)-E_0}$ for every $W$.

Even reddening of $Q_J$ alone does not suffice. In the quiver
of Example~\ref{ex:jacobian} the same formula holds for $H=e_0$
and $W=C^r$, $r\ge1$, where $C$ is the oriented triangle.
On $Q_J$ the derivatives generate all paths of length $3r-1$.
The Jacobian dimension $3(3r-1)$ distinguishes the families
as above. The sequence $(1,2,3,1)$ is reddening on the triangle.
For $r>1$ any first mutation there leaves a two-cycle,
since $C^r$ has no cubic term.

\smallskip\noindent\emph{Speyer's quiver.}
Equip the quiver on the right with principal coefficients.
There is no pointed element of $\cU$ with mutable
degree $-e_1$. In particular, this seed admits no global cluster
basis indexed by all tropical points in the sense of \cite{FL}.

Give the mutable variables degree one and the frozen variables
degree zero. Each exchange row has degree zero. We adapt Speyer's
argument \cite[Lemmas~1--2]{Speyer} directly to the quantum torus.
Every term of a pointed element of mutable degree $-e_1$ has total
degree $-1$. Let $-r<0$ be the least mutable exponent among
all its terms, attained at vertex $i$. On the line through this
term parallel to $E_i$ the exponent at $i$ is constantly $-r$.
Laurentness after mutation at $i$ forces the coefficient polynomial
on this line to be divisible by $Q_r$, by the exchange formula
of \cite[\S2.1, Lemma~2.1]{FL}. Indeed the only denominator
is $Q_r$, whose constant term is one.

The two extreme terms on this line are therefore at least $r$
steps apart. Each step increases one of the other two exponents
by three and decreases the other by three. At one extreme an
exponent is at least $-r+3r=2r$. The total degree there is at
least $2r-r-r=0$, a contradiction.

\section{The global cluster basis and its graded coefficients}\label{sec:dt}

We keep $D=I_n$ and the notation of \S\ref{sec:potential}.
We assume reddening only where indicated, and we no longer
assume Jacobi-finiteness.

\subsection{Injectives and reconstruction}
If $Q$ admits a reddening sequence, every nondegenerate potential
on $Q$ is Jacobi-finite \cite[Corollary~5.2]{Kel}. We need only
admissibility along one such sequence.

\begin{lem}\label{lem:pathfinite}
Suppose a reddening sequence starting at $t$ is admissible for
an algebraic potential $W$. Then the completed Jacobian algebra
$\mathcal A$ of $(Q,W)$ is finite dimensional. For $h,d\in\N^n$,
\[ C_h(d;1)=\chi_{\rm top}\bigl(\operatorname{Gr}_d(\mathcal J_h)\bigr), \]
where $\chi_{\rm top}$ denotes the topological Euler characteristic.
\end{lem}
\begin{proof}
Label the successor variables by their mutable degrees $-e_i$.
Starting with the zero representation decorated by $h$ in the
successor, mutate back to $t$ as in \cite[(5.2)]{DWZII}. This
gives a finite-dimensional nilpotent $\mathcal A$-module $M$
with decoration $V=(V_i)_i$.

The decorated representation $(M,V)$ has $g$-vector $-h$ and
ordinary $F$-polynomial $F_{-h}$. Indeed, the induction in
\cite[Theorem~5.1 and Lemma~5.2]{DWZII} requires only that the
reduced quivers before and after each step have no two-cycles.
For direct sums the $g$-vectors add and the $F$-polynomials
multiply \cite[Proposition~3.2 and \S4]{DWZII}.

At vertex $i$ use the maps of \cite[(1.8)--(1.12)]{DWZII},
\[ M_i\xrightarrow{\beta_i}\bigoplus_{i\to k} M_k\xrightarrow{\gamma_i}\bigoplus_{j\to i} M_j. \]
Here $\beta_i$ is the outgoing map. For $a:j\to i$ and
$b:i\to k$, the $(a,b)$ entry of $\gamma_i$ acts by the
paths left after deleting the consecutive arrows $a,b$ from
$W$, with their coefficients. The Jacobian relations give
$\gamma_i\beta_i=0$. Write $s_i=\dim\ker\beta_i$
and $r_i=\dim(\ker\gamma_i/\operatorname{im}\beta_i)+\dim V_i$.
The $E$-invariant of \cite[\S7]{DWZII} vanishes on the sum of
negative simples and is preserved by mutation. Thus
\cite[(1.13), Corollaries~7.2 and~8.3]{DWZII} give
\[ r_i-s_i=-h_i,\qquad r_i s_i=0. \]
It follows that $V=0$, the socle of $M$ has dimension vector $h$ and
$\ker\gamma_i=\operatorname{im}\beta_i$ for every $i$.

Every extension of a vertex simple by $M$ splits. Indeed, lift a
generator at $i$. Its outgoing images lie in $\ker\gamma_i$ by
the Jacobian relations. Subtracting a vector of $M_i$ kills all
these images and gives a section. By induction on length, $M$ is
injective among finite-dimensional nilpotent modules $N$, with
$\dim_\C\Hom_{\mathcal A}(N,M)=h\cdot\dim N$.

Take $h=\mathbf1$ and $N=\mathcal A/\mathfrak m^r$. Evaluation
at $1$ embeds this Hom space into $M$, so $\dim_\C N\le\dim_\C M$
for every $r$. The quotients stabilize and $\mathcal A$ is
separated, proving Jacobi-finiteness. For arbitrary $h$ we now
have $M\simeq\mathcal J_h$, and the formula follows from the
definition of the $F$-polynomial \cite[(1.6)]{DWZII}.
\end{proof}

Thus $\dim_\C\mathcal A(i,j)$ is independent of $W$ under this
hypothesis. It equals the degree of $F_{-e_j}$ in $y_i$ since the
whole injective contributes its dimension vector. Admissibility
along a fixed reddening sequence holds on a nonempty Zariski open
set of finitely many coefficients of $W$ \cite[Proposition~7.3]{DWZ}.
On the empty quiver we use the empty sequence.

\begin{prop}[Identification and reconstruction]\label{prop:recover}
Let $W$ be an algebraic potential. If a reddening sequence
starting at $t$ is admissible for $W$, then $L_{p,t}^W=L_p$
for every $p$.

Now suppose $W$ is Jacobi-finite. Let $H\in\N^n$ and
$J=\{j:H_j=0\}$. If a reddening sequence of $Q_J$ is admissible
for $W_J$, then $I_{H,t}^W$ or any frozen translate determines
the entire family. To recover $b_g^W(d)$ from the $C_H^W(b)$
with $b\le d$, it suffices to impose this hypothesis on
$J\cap\operatorname{supp}d$.

If $t$ admits a reddening sequence, then for any Jacobi-finite
$W$ we have $L_{p,t}^W=L_p$ for all $p$ if and only if
\[ I_{H,t}^W=I_H,\qquad C_{\mathbf1}^W(b)=C_{\mathbf1}(b)\quad\text{for all }b\text{ supported on }J. \]
The second equality is automatic under the admissibility
hypothesis on $J$.
\end{prop}

\begin{proof}
By Lemma~\ref{lem:pathfinite} we may apply \eqref{eq:covariance}
along the reddening sequence. In the successor, $I_{\mathbf1}$
has mutable exponents $\mathbf1$ and degree the tropical image
of $(-\mathbf1,0)$ (\S\ref{sec:unique} and \cite[Theorem~1.1]{FL}).
Costability gives the same monomial for the mutated potential,
hence $I_{\mathbf1,t}^W=I_{\mathbf1}$.

For $H=\mathbf1$ the products in \eqref{eq:reconstruct} are
$[X_t^{p+k(\mathbf1,0)}I_{k\mathbf1}]$. For large $k$ the first
factor has nonnegative mutable exponents, so the products are
triangular in the global basis by \cite[Proposition~2.7]{FL}.
Uniqueness in \S\ref{sec:unique} gives $L_{p,t}^W=L_p$.

Applying this to $t_J$, or $t_{J\cap\operatorname{supp}d}$ for one
coefficient, supplies the restricted family in Lemma~\ref{lem:reconstruct}.
Frozen translation preserves all coefficients.

For the criterion compare $W$ with a potential $U$ admitting a
reddening sequence at $t$. Since $U$ gives the global basis, the
two equalities are necessary and suffice by Lemma~\ref{lem:reconstruct}.
If $W_J$ admits such a sequence on $J$, we can require it also
for $U_J$ since restriction is surjective and the two open
conditions intersect. Then both restrictions give the global
basis on $t_J$, proving the second equality.
\end{proof}

Together with \eqref{eq:Wproduct} and Theorem~\ref{thm:finitefamily},
this proves Theorem~\ref{thm:mutIntro}.

\subsection{Graded coefficients}\label{sec:coeff}
Fix a reddening sequence $\mathbf k$ starting at $t$ and an
algebraic potential $W$ for which it is admissible. Write
$\ev_d=\ev_d^W$. For $g=f-h$ recall that
$r=f\cdot d$, $n_d=-\chi(d,d)-g\cdot d$ and
$\Delta=h\cdot d-\chi(d,d)=n_d+r$.

Embed $U_d$ as a closed subvariety of affine space with $0_d$
at the origin. For $0<|\eta|\ll\epsilon\ll1$ let $B_\epsilon$
be the open ball in $U_d$ about $0_d$ and $T=B_\epsilon\cap w_d^{-1}(\eta)$.
By the stalk formula \cite[Corollary~4.14]{Dimca} and proper base
change, the relative groups
\begin{equation}\label{eq:relative}
 M_{h,d}^i=H^i\bigl(\pi_h^{-1}B_\epsilon,\pi_h^{-1}T\,;\Q\bigr)
 \simeq H^i\bigl((\cyc_{w_d}\pi_{h*}\Q_{X_{h,d}})_{0_d}\bigr)
\end{equation}
are naturally compatible with cup product on $X_{h,d}$.

\begin{proof}[Proof of Theorem~\ref{thm:coeffIntro}]
Lemma~\ref{lem:pathfinite} and Proposition~\ref{prop:recover}
give Jacobi-finiteness and $L_{p,t}^W=L_p$. Comparing Laurent
coefficients gives $l_g(d)=\ev_d(\mathbf K_g(d))$, while
\eqref{eq:Wproduct} gives
\begin{equation}\label{eq:answer}
 N_{g,g'}(c)=\ev_c\bigl(\mathbf N_{g,g'}(c)\bigr).
\end{equation}

For a perverse sheaf $P$ on $U_d$ write
$\Phi_d(P)=H^0((\cyc_{w_d}P)_{0_d})$. On perverse sheaves
whose vanishing cycles near $0_d$ are supported at most at
$0_d$, this functor is exact by perverse exactness of
$\cyc_{w_d}$. By \S\ref{sec:reconstruct} and \eqref{eq:normal}
we have $[v^j]N_{g,g'}(c)=\dim\Phi_c(\pH^j\mathbf N_{g,g'}(c))$.

Lemma~\ref{lem:finsupport} gives the same support condition for
the perverse cohomology of $\cP_{(0,h),d}$ and its subquotients.
By \eqref{eq:normal} and the stalk description of \eqref{eq:relative},
\[ \Phi_d(\pH^a\cP_{(0,h),d})\simeq M_{h,d}^{a+\Delta},\qquad [v^j]l_g(d)=\dim\Phi_d(\pH^j\mathbf K_g(d)). \]
In particular, taking $f=0$ gives
\begin{equation}\label{eq:outgoing}
 C_h(d)=\sum_i\dim M_{h,d}^i\,v^{i-\Delta}.
\end{equation}
For general $f$, apply $\Phi_d$ to the image in
Proposition~\ref{prop:stable}. Since $\Delta-r=n_d$, we obtain
\[ \Phi_d(\pH^j\mathbf K_g(d))\simeq\operatorname{im}\bigl(e_f\smile-:M_{h,d}^{j+n_d}\longrightarrow M_{h,d}^{j+n_d+2r}\bigr). \]
This proves the rank formula.

The relative Lefschetz operator for $\pi_{\framing,d}$
preserves the sum of the simple perverse summands supported on
the unframed locus, since maps between nonisomorphic simples
vanish. Hence the primitive decomposition \cite{BBD,Saito}
restricts to $\cK_{\framing,d}$. Applying $\Phi_d$ to a string
of length $j+1$ gives a multiple of $v^j+v^{j-2}+\cdots+v^{-j}$.
Proposition~\ref{prop:weightedparity} gives the required parity,
since $\lambda_{I_n}(d)\equiv\chi(d,d)\pmod2$.
\end{proof}

Every seed in the mutation class admits a reddening sequence
\cite[Theorem~4.7]{Kel}. In each seed choose trace generators for $\C[U_d]$ including the
traces of all cycles whose coefficients occur in the open condition
preceding Proposition~\ref{prop:recover}. In this embedding a general
linear form is the trace of an admissible potential, so the rank
formula applies.

The graded formulas hold for any Jacobi-finite $W$ giving the
global cluster basis. Both properties are preserved along
admissible paths by \cite[Corollary~6.6]{DWZ},
\eqref{eq:covariance} and \cite[Theorem~1.1]{FL}.

\begin{cor}[Equality in the coefficient bound]\label{cor:rankbound}
For $\framing=(f,h)$, $g=f-h$ and $r=f\cdot d$ we have
\[ [v^j]l_g(d)\le [v^{|j|+r}]C_h(d), \]
with equality precisely when the map in Theorem~\ref{thm:coeffIntro}
for this $j$ has maximal rank. In particular, $l_g(d)=0$ if
$\deg_v C_h(d)<r$, with $\deg_v0=-\infty$.

To test equality using only smaller displacements, set
\[ s_d=\max_{\substack{a+b=d\\a,b\ne0}}\deg_v\bigl(A_{\framing}(a)\,l_{g-aB}(b)\bigr),\qquad \max\varnothing=-\infty. \]
The inequality is strict exactly when $j\equiv n_d\pmod2$ and
$|j|\le s_d$. Thus equality holds in all degrees if and only if
$s_d<0$. It suffices to test $j=0$ for even $n_d$ and $j=1$ for
odd $n_d$.
\end{cor}

\begin{proof}
By \eqref{eq:outgoing} the two dimensions are
$[v^{j\pm r}]C_h(d)$. Symmetry and unimodality in steps of two
give $[v^{|j|+r}]C_h(d)$ as their minimum.
For $k=|j|$, bar invariance and \eqref{eq:factor} give
\[ [v^{k+r}]C_h(d)-[v^k]l_g(d)=\sum_{\substack{a+b=d\\a,b\ne0}}[v^k]\bigl(A_{\framing}(a)\,l_{g-aB}(b)\bigr). \]
Indeed, $A_{\framing}(a)\in u\N[u]$ for $a\ne0$ by triangularity
and \eqref{eq:answer}, so the term with $a=d\ne0$ contributes
nothing. Each summand is a nonnegative combination of
$[v^{k+t}]l_{g-aB}(b)$ with $t>0$. By Theorem~\ref{thm:coeffIntro}
the difference therefore decreases weakly in steps of two and
vanishes unless $k\equiv n_d\pmod2$. If $s_d\ge0$, there is no
cancellation at $k=s_d$, and all higher coefficients vanish.
If $s_d<0$, the difference is identically zero.
\end{proof}

For an acyclic quiver we can evaluate the bound explicitly.
Starting at the sinks, we choose at $i$ a $d_i$-plane in
$\C^{h_i}\oplus\bigoplus_{i\to j}\mathcal V_j$. Thus $X_{h,d}$
is a tower of Grassmann bundles. Since $U_d$ is a point and
$W=0$, \eqref{eq:outgoing} and the Grassmann bundle formula give
\begin{equation}\label{eq:grassproduct}
 C_h(d)=\prod_i H_{m_i(d),d_i},\qquad m_i(d)=h_i+\sum_{i\to j}d_j .
\end{equation}
Thus $C_h(d)\ne0$ if and only if $d_i\le m_i(d)$ for every $i$.

\subsection{A graded character}
For $f=[g]_+$ and $h=[-g]_+$ let $\mathcal B_{g,d}^j$ be the
image in Theorem~\ref{thm:coeffIntro}. For $p$ with mutable part
$g$ the theorem gives the finite sums
\[ L_p=\sum_{d,j}\dim\mathcal B_{g,d}^j\,v^j X^{p-dE}, \qquad F_g(y)=\sum_d\dim\mathcal B_{g,d}^\bullet\,y^d . \]
By parity in \eqref{eq:outgoing}, $M_{h,d}^i=0$ for odd $i$, so
$[y^d]F_g$ is the Euler characteristic of the unshifted image.
Since $L_p(1)=x^p F_g(x^{-E_1},\ldots,x^{-E_n})$, for principal
coefficients we recover $F_g$ by setting mutable variables to one
and removing the leading frozen monomial. Changing the compatible
form rescales the grading componentwise \cite[Corollary~2.6]{FL}.

\begin{ex}[A nontrivial unframed quotient]\label{ex:triangle}
Take $d=h=(1,1,1)$ on the triangle with potential $W=x_3x_2x_1$
and reddening sequence $(1,2,3,1)$. We label the arrows by
their scalars and draw the framing vertex as a square.
\[
\begin{tikzpicture}[quiver]
  \qtriangle
  \node[framing] (inf) at (0,0) {$\infty$};
  \draw[qarrow] (1) -- node[arrowlabel,left=3pt] {$x_1$} (2);
  \draw[qarrow] (2) -- node[arrowlabel,below=2pt] {$x_2$} (3);
  \draw[qarrow] (3) -- node[arrowlabel,right=3pt] {$x_3$} (1);
  \draw[qarrow] (1) -- node[arrowlabel,right=1.35pt] {$J_1$} (inf);
  \draw[qarrow] (2) -- node[arrowlabel,below right=-1pt] {$J_2$} (inf);
  \draw[qarrow] (3) -- node[arrowlabel,below left=-1pt] {$J_3$} (inf);
\end{tikzpicture}
\qquad U_d=\mathbb A^1,\qquad w_d=z=x_1x_2x_3.
\]
The cyclic derivatives kill all paths of length two. Thus $W$ is
\emph{rigid} (every cycle lies in the Jacobian ideal up to cyclic
permutation), hence nondegenerate \cite[Corollary~8.2]{DWZ}.
For $z\ne0$ normalize two arrow scalars to one. The nonzero triple
of framing maps up to scale gives a product with $\mathbb P^2$
over the punctured line.

At $0$ let $S=\{i:x_i=0\}\ne\varnothing$. Costability means
$J_i\ne0$ for $i\in S$. We can normalize these entries and the
nonzero arrow scalars to one, leaving $\mathbb A^{3-|S|}$.
Filtering by the number of zero arrows thus gives an affine paving
with Poincar\'e polynomial $1+3v^2+3v^4$.

By the decomposition theorem the summands with full support
extend constant local systems, so only those supported at $0$
contribute to vanishing cycles. Subtracting the nearby fiber and
shifting by $\Delta=3$ gives
\[ C_h(d)=v^{-3}\bigl((1+3v^2+3v^4)-(1+v^2+v^4)\bigr)=2(v+v^{-1}). \]
Thus $[y_1y_2y_3]F_{-h}=4$ although the special fiber has total
Betti number seven.
\end{ex}

\section{Quantum positivity and changes of framing}\label{sec:positive}

\subsection{Quantum positivity for arbitrary compatible forms}\label{sec:other}
\begin{proof}[Proof of quantum positivity in Theorem~\ref{thm:main}]
For $D=I_n$ formula~\eqref{eq:answer} is a graded dimension.
Restoring $v^{\Lambda(p,q)}$ only shifts the exponents.

For general $D$ we have $BD=DB$, so $\kappa_i$ is constant,
say $\kappa_\alpha$, on each connected component $B_\alpha$.
Each component inherits a reddening sequence. By
\cite[Corollary~2.6]{FL}, $l_g(a)$ factors over the components
with $v$ replaced by $v^{\kappa_\alpha}$ in the formula for $D=I$.
Since $gDb^{\tpose}-g'Da^{\tpose}-aBDb^{\tpose}$ is the sum of
the component exponents in \eqref{eq:power} weighted by $\kappa_\alpha$,
the normalized structure constants factor in the same way by
uniqueness in \eqref{eq:desired}. For an empty mutable quiver
use based monomial multiplication.
\end{proof}

\begin{cor}\label{cor:parity}
For $D=I_n$, every exponent of $v$ in the normalized structure
constant $N_{g,g'}(c)$ is congruent to $\chi(c,c)+(g+g')\cdot c$
modulo two.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:weightedparity} with $D=I_n$.
Then $\lambda_D(c)=\chi(c,c)$ modulo two.
\end{proof}

For a frozen vertex $j$ write $\nu_j$ for the least exponent of
its variable in a nonzero Laurent polynomial. For an element of
$\cU$ this \emph{frozen order} is independent of the seed
\cite[Lemma~3.1]{FL}. Given a set $P$ of frozen vertices, a lift
is \emph{regular along $P$} if its orders at all $j\in P$ are
nonnegative. We write $\cU_P$ for the upper cluster algebra with
the variables in $P$ kept polynomial.

\begin{cor}\label{cor:regular}
The regular lifts form a basis of a subalgebra of $\cU_P$ with
quantum positive structure constants. They form a basis of
$\cU_P$ if and only if, for each tropical point $p$ and $j\in P$,
the specialization $L_p(1)$ and the classical theta function
$\vartheta_p$ have the same order at $j$.
\end{cor}
\begin{proof}
By Theorems~\ref{thm:coeffIntro} and~\ref{thm:main}, all Laurent
coefficients and structure constants are quantum positive. Thus
every lift occurring in a product of regular lifts is regular, and
specialization preserves all exponents. Now apply
\cite[Theorem~3.5]{FL} with $\nu_j(L_p)=\nu_j(L_p(1))$.
\end{proof}

If each vertex in $P$ is a source or a sink in some seed,
possibly depending on the vertex, the regular lifts form a basis
of $\cU_P$ by \cite[Corollary~3.4]{FL}.

\subsection{Increasing the two framings}
Take $D=I_n$ and $W$ as in Theorem~\ref{thm:coeffIntro}.
Enlarging both framings by the same vector increases the
coefficients of the product of initial and injective cluster
monomials. We bound the perverse degrees of the new summands.

\begin{thm}\label{thm:bar}
Let $\framing=(f,h)$ and $0\ne c\in\N^n$. For each $i$,
\begin{equation}\label{eq:monotone}
 A_{(f+e_i,h+e_i)}(c)-A_{(f,h)}(c)\in u^{f_i+h_i+1}\N[u].
\end{equation}
The difference is zero if $c_i=0$ and is $u^{f_i+h_i+1}$ if $c=e_i$.
For $j\ge1$ and $f,h\ge c$ we have
\begin{equation}\label{eq:stableIC}
 [u^j]A_{(f,h)}(c)=\dim H^0\bigl((\cyc_{w_c}\pH^{-j}
          i_{\framing,c}^*\cI_{\framing,c})_{0_c}\bigr).
\end{equation}
For fixed $f-h$ the perverse sheaf inside the vanishing cycles
is independent of the choice of $f,h\ge c$ up to isomorphism
once $f_i+h_i\ge j$ for every $i$ with $c_i>0$.
\end{thm}

\begin{proof}
Let $t\in\N^n$. Using the vanishings in Lemma~\ref{lem:strict}, apply
Corollary~\ref{cor:assoc} first to $f+t,-t,-h$ and
then to $f,t,-t$. We obtain
\begin{equation}\label{eq:barincrement}
 \begin{aligned}
 \mathbf N_{f+t,-h-t}(c)\simeq
 \bigoplus_{a+b+d=c}
 &\bigl(\mathbf N_{t,-t}(a)\odot\mathbf N_{f,-aB}(b)
                   \odot\mathbf N_{f-(a+b)B,-h}(d)\bigr)\\[-2pt]
 &\hspace{12mm}[(f+h)\cdot a+h\cdot b].
 \end{aligned}
\end{equation}
When $a=0$ the middle factor forces $b=0$, leaving
$\mathbf N_{f,-h}(c)$.
Take $t=e_i$. The complex $\mathbf N_{t,-t}(a)$ is a direct
summand of $\cP_{(0,t),a}[t\cdot a]$ by \eqref{eq:sheafproduct}.
For $a\ne0$ this vanishes unless $a_i>0$, by costability.
Thus the remaining summands in \eqref{eq:barincrement} have
perverse degrees at most $-1-f_i-h_i$, by Lemma~\ref{lem:strict}
and exactness of finite direct image.

For $f,h\ge c$ the same lemma identifies
$\mathbf N_{f,-h}(c)$ with $i_{\framing,c}^*\cI_{\framing,c}$.
Enlarging one coordinate at a time and comparing two choices
with a common enlargement proves the asserted stability of
$\pH^{-j}$.

The support condition used in \eqref{eq:answer} holds for
$\mathbf N_{f,-h}(c)$ and all the summands in
\eqref{eq:barincrement}. Thus \eqref{eq:normal} converts the
bound on perverse degrees into \eqref{eq:monotone}. For $f,h\ge c$ the
same formula gives \eqref{eq:stableIC}.

The bound is sharp at $c=e_i$. Indeed, $X_{e_i,e_i}$ is a point,
so \eqref{eq:outgoing} gives $C_{e_i}(e_i)=1$. Thus
$A_{(e_i,e_i)}(e_i)=u$ by
\eqref{eq:factor}. Only $a=e_i$, $b=d=0$ contributes to
the increment in \eqref{eq:barincrement}. The difference in
\eqref{eq:monotone} is exactly $u^{f_i+h_i+1}$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
By \S\ref{sec:other}, $A_{(f,h)}(c)$ is a product over the
connected components of $B$, with $u$ replaced by
$u^{\kappa_\alpha}$ on component $\alpha$. A component on which
$c$ vanishes contributes one. All factors have nonnegative
coefficients and only nonnegative powers of $u$. Increasing
$f_i,h_i$ by one changes only the factor containing $i$.
By Theorem~\ref{thm:bar} the increment is zero for $c_i=0$ and
otherwise belongs to $u^{\kappa_i(1+f_i+h_i)}\N[u]$.
Multiplying by the unchanged factors proves the bound.
For $c=e_i$ all these factors equal one, giving the asserted
equality.
\end{proof}

\subsection{Examples of products}
We take $D=I_n$ and write the entries of a displacement
as separate arguments.

\begin{ex}[A square for the Kronecker quiver]\label{ex:kr}
Take $r\ge3$ arrows from $1$ to $2$, so $B_{12}=-r$, and set
$g=(1,-1)$. For a full degree $p$ with mutable part $g$, the coefficient
of $L_{2p-(1,1)E}$ in $L_p^2$ is
\[ N_{g,g}(1,1)=v^{r-2}+v^{2-r}. \]

For $f=k e_1$ and $h=k e_2$ with $k\ge1$, \eqref{eq:grassproduct}
gives $C_h(e_1)=0$,
$C_h(e_2)=[k]$ and $C_h(1,1)=[k][r]$. Thus $A_{\framing}(e_i)=0$
by \eqref{eq:factor} and bar invariance, so $s_{(1,1)}=-\infty$.
Corollary~\ref{cor:rankbound} for $k=1,2$ gives
\[ l_g(1,1)=[r-1],\qquad l_{2g}(1,1)=[r-1]+[r-3]. \]
In \eqref{eq:desired} the two structure constants at unit displacements
vanish, and the left side at $(1,1)$ is $2[r-1]$. Subtraction gives
$[r-1]-[r-3]$, as asserted. For $r=4$ we obtain
\[
\begin{tikzpicture}[quiver]
  \node[vertex] (1) at (0,0) {$1$};
  \node[vertex] (2) at (2.2,0) {$2$};
  \foreach \a in {-34,-12,12,34}
    \draw[qarrow] (1) to[bend left=\a] (2);
\end{tikzpicture}
\qquad N_{g,g}(1,1)=v^2+v^{-2}.
\]
Thus the unimodality in Theorem~\ref{thm:coeffIntro} can fail for
structure constants.
\end{ex}

\begin{ex}[An oriented cycle with a subtractive step]\label{ex:cycle}
Take $f=h=d=(1,1,1)$ on the following quiver. We use
\eqref{eq:factor} to compute the coefficient of $L_{-dE}$ in
$[X^{(d,0)} I_d]$.
\[
\begin{tikzpicture}[quiver,scale=.82]
  \qtriangle
  \qdouble{1}{2}
  \qdouble{2}{3}
  \qtriple{3}{1}
\end{tikzpicture}
\qquad
 B=\begin{pmatrix}0&-2&3\\2&0&-2\\-3&2&0\end{pmatrix},
 \qquad A_{\framing}(d)=N_{d,-d}(d).
\]
By \eqref{eq:c} the sequence $(2,3,1,2,3,2)$ has final vectors
$-e_3,-e_2,-e_1$. The successive $c$-vectors at the mutation sites are
$e_2,e_3,(1,2,1),-e_2,e_1,e_2$.
Apply the squarefree rule of \S\ref{sec:signed}. The vector
$(1,2,1)$ cannot occur. To reach $d$ we choose $e_1,e_3$
and one of the three occurrences of $e_2$. In order of application
these choices give $[3][2]$, $[2]$ and $[4]$, respectively.
The same rule on one or two vertices gives, for $r_{ij}=|B_{ij}|$,
\[ C_h(e_i)=1,\qquad C_h(e_i+e_j)=[r_{ij}+1]\ (i\ne j),\qquad C_h(d)=2[4]+2[2]. \]

Equation \eqref{eq:factor} gives
$A_{\framing}(e_i)=u$ and $A_{\framing}(e_i+e_j)=u^{2+r_{ij}}$.
The remaining terms in \eqref{eq:factor} at $d$ use the coefficients
\[ \begin{array}{c|ccc}
 i & 1 & 2 & 3\\ \hline
 l_{-e_iB}(d-e_i) & [2] & [2] &0\\
 l_{-(d-e_i)B}(e_i)&0&0&1
 \end{array} \]
Indeed, on $r$ arrows $j\to k$ we compute the coefficient at
$e_j+e_k$ for degree $p e_j-q e_k$ with $p,q\ge0$ as in
Example~\ref{ex:kr}. We take the nonpositive powers of $u$ in
$u^p[q][r]$ and reflect the negative powers. The three expressions in the first row thus
come from $u^2[3][2]$, $u^2[2][3]$ and $u^3[2]^2$. On a single
vertex $i$ the coefficient is $[\max(0,-g_i)]$. These computations
use restriction to the support of the displacement, proved
independently in Proposition~\ref{prop:freeze} below. We obtain
\[ A_{\framing}(d)=u^3(2[4]+2[2])-2u[2]-u^4 =2u^2+3u^4+2u^6. \]
\end{ex}

\begin{ex}[A mutation class with no acyclic seed]\label{ex:six}
Partition the vertices of $Q_0$ into $A_1=\{1,2\}$, $A_2=\{3,4\}$
and $A_3=\{5,6\}$. Each vertex has one arrow to each vertex of
the next pair in cyclic order. Use principal coefficients with the
form of \S\ref{sec:algebra}.
For $d=\mathbf1$, $g=(1,1,-1,-1,-1,-1)$ and $p=(g,0)$,
neither $L_p$ nor $L_{-p}$ is a localized cluster monomial.
The coefficient of the frozen monomial $X^{(0,d)}$ in their
product $L_pL_{-p}$ in the global cluster basis is
\[ N_{g,-g}(d)=6+11v^2+6v^4+v^6. \]

Successive mutations at $1,3,4$
give $Q_1,Q_2,Q_3$. We draw only the mutable vertices.
\[
\begin{tikzpicture}[quiver]
  \begin{scope}
    \node[vertex] (1) at (0,1.60) {$1$};
    \node[vertex] (3) at (-1.64,-1.22) {$3$};
    \node[vertex] (5) at (1.64,-1.22) {$5$};
    \node[vertex] (2) at (0,-.83) {$2$};
    \node[vertex] (4) at (.48,0) {$4$};
    \node[vertex] (6) at (-.48,0) {$6$};
    \def\arcs{1/3,1/4,2/3,2/4,3/5,3/6,4/5,4/6,5/1,5/2,6/1,6/2}
    \foreach \i/\j in \arcs \draw[qarrow] (\i) -- (\j);
    \node at (0,-1.91) {$Q_0$};
  \end{scope}
  \foreach \k/\x in {1/4.10,2/7.95,3/11.80}{
    \begin{scope}[xshift=\x cm]
      \node[vertex] (1) at (-1.40,0) {$1$};
      \node[vertex] (2) at (1.40,0) {$2$};
      \foreach \i/\y in {3/1.34,4/.53,5/-.53,6/-1.34}
        \node[vertex] (\i) at (0,\y) {$\i$};
      \ifnum\k=1
        \def\arcs{1/5,1/6,5/2,6/2,2/3,2/4,3/1,4/1}
      \else\ifnum\k=2
        \def\arcs{1/5,1/6,5/2,6/2,1/3,3/2,2/4,4/1,2/1}
      \else
        \def\arcs{1/5,1/6,5/2,6/2,1/3,3/2,1/4,4/2}
        \qdouble{2}{1}
      \fi\fi
      \foreach \i/\j in \arcs \draw[qarrow] (\i) -- (\j);
      \node at (0,-1.91) {$Q_{\k}$};
    \end{scope}
  }
\end{tikzpicture}
\]
Each quiver contains an oriented cycle. The table gives the index
$j$ for which $\mu_k Q_i$ is isomorphic to $Q_j$, so the four
quivers exhaust the mutation class up to relabeling.
\[ \begin{array}{c|cccccc}
 i\backslash k&1&2&3&4&5&6\\ \hline
 0&1&1&1&1&1&1\\
 1&0&0&2&2&2&2\\
 2&2&2&1&3&1&1\\
 3&3&3&2&2&2&2
 \end{array} \]
Thus no seed in the mutation class is acyclic.
The sequence $(1,6,4,3,5,2,1,4,5,6,3,2)$ is a reddening
sequence. The final vectors in \eqref{eq:c} are $-e_{\tau(i)}$
with $\tau=(3\,4)(5\,6)$.

For a subset $S$ write $e_S=\sum_{i\in S}e_i$. For $i\in A_1$, successive quantum
exchanges along this sequence give
\[ C_{e_i}(y)=1+\sum_{S\subseteq A_3}y^{e_i+e_S} +\sum_{\varnothing\ne S\subseteq A_2}y^{e_i+e_{A_3}+e_S} +y^{2e_i+e_{A_3}+e_{A_2}}. \]
Cyclic permutation of the three sets gives the other variables. We
compute $C_h$ by multiplying these injective monomials using
\eqref{eq:power}, discarding displacements outside $0\le a\le d$.
For a degree $x$ use $f=[x]_+$ and $h=[-x]_+$ in \eqref{eq:factor}.
After subtracting the proper terms, the nonpositive powers of $u$ and
bar symmetry give $l_x$. Subtracting $l_x$ gives
$A_{\framing}$. This determines each entry by increasing total displacement.

For the two squares this calculation and \eqref{eq:desired} give
\[ N_{g,g}(1,1,1,1,0,0)=N_{-g,-g}(1,1,0,0,1,1)=1. \]
A localized cluster monomial squares to a single basis element, so
these lower terms prove the first assertion. For the mixed product,
$dB=0$ and $k_{g,-g}(a,d-a)=-2$ for every $a\le d$. The two sums
in the triangular subtraction at $d$ are
\begin{align*}
 v^2\sum_{a+b=d}l_g(a)l_{-g}(b)
    &=v^{-2}+6+13v^2+6v^4+v^6,\\
 \sum_{\substack{c+e=d\\ e\ne0}}N_{g,-g}(c)\,l_{-cB}(e)
    &=v^{-2}+2v^2.
\end{align*}
The second sum has contributions $v^{-2},v^2,v^2$ at $c=e_{A_1},e_{A_2},e_{A_3}$,
respectively, and no others. The difference gives the asserted coefficient,
since $-dE=(0,d)$.
\end{ex}

\subsection{Skew-symmetrizable seeds}\label{sec:valued}

Here $B$ is skew-symmetrizable and admits a reddening sequence.
We use the pairing and the weighted exponents of \S\ref{sec:weight}.

\begin{prop}[Restriction to the support]\label{prop:freeze}
Restricting $B,D$ and the mutable degrees to any $J$ containing
the support of $d$ preserves $l_g(d)$, $N_{g,g'}(d)$ and
$A_{(f,h)}(d)$. If $B_{J,J}$ is skew-symmetric, these polynomials
are quantum positive and Theorem~\ref{thm:main} holds at $d$.
\end{prop}

\begin{proof}
Freeze the mutable vertices outside $J$. The resulting seed
still admits a reddening sequence \cite[Theorem~5.7]{QinFreeze}.
By Qin's freezing theorem \cite[Theorem~3.17]{QinLie} and
\cite[Theorem~2.8]{FL}, deleting the terms of $L_p$ with
displacement outside $\N^J$ gives the global cluster basis element
of full degree $p$ in the frozen seed. Here we embed $\N^J$ by
extending vectors by zero. This proves the assertion for $l_g$.

In \eqref{eq:desired} the vectors $a,b,c,e$ lie in $\N^J$,
so the shifts and restricted degrees agree with those for the
frozen seed. Triangularity gives the claims for $N$ and $A$.
If $B_{J,J}$ is skew-symmetric, apply Theorems~\ref{thm:coeffIntro}
and~\ref{thm:main} on $J$ with the substitutions of
\S\ref{sec:other}. Changes outside $J$ have no effect.
\end{proof}

\begin{prop}[Degree bound for changes of framing]\label{prop:signed}
For $f,h,c\in\N^n$ and each mutable vertex $i$,
\[ A_{(f+e_i,h+e_i)}(c)-A_{(f,h)}(c)\in u^{1+\kappa_i(f_i+h_i)}\Z[u],\qquad\text{with difference zero if }c_i=0. \]
\end{prop}

\begin{proof}
For $t\in\N^n$ expand the normalized product of the four
localized cluster monomials of mutable degrees $f,t,-t,-h$.
Multiplying the middle two first gives the scalar counterpart of
\eqref{eq:barincrement},
\begin{equation}\label{eq:scalarinc}
\begin{aligned}
 A_{(f+t,h+t)}(c)=
 \sum_{a+b+d=c}&u^{\langle f+h,a\rangle+\langle h,b\rangle}
 A_{(t,t)}(a)\\[-2pt]
 &{}\cdot N_{f,-aB}(b)N_{f-(a+b)B,-h}(d).
\end{aligned}
\end{equation}
Indeed, \eqref{eq:power} with the weights of \S\ref{sec:weight}
gives factors $u^{\langle f,a\rangle}$ on multiplying on the left
and $u^{\langle h,a+b\rangle}$ on multiplying on the right.
Grouping the first two and last two factors instead gives
the left side.

For $a=0$ we must have $b=0$, giving $A_{(f,h)}(c)$.
Take $t=e_i$. By Proposition~\ref{prop:freeze} we have
$A_{(t,t)}(a)=0$ for $a\ne0$ with $a_i=0$, since the two
restricted degrees are zero. Each of the three factors in
\eqref{eq:scalarinc} belongs to $u\Z[u]$ at nonzero displacement
by \cite[Proposition~2.7]{FL} and equals one at zero. Thus the
increment belongs to $u^{1+\kappa_i(f_i+h_i)}\Z[u]$.
When $c_i=0$ only the term with $a=b=0$ remains.
\end{proof}

\begin{prop}\label{prop:localpositive}
If every connected component of the principal submatrix on
the support of $d$ is skew-symmetric or of finite type, the Laurent coefficients and normalized structure
constants at $d$ are quantum positive, and $A_{(f,h)}(d)$
increases coefficientwise when we enlarge $f,h$ together.
For arbitrary $B$, $l_g(d)$ is quantum positive if $|d|\le2$.
\end{prop}
\begin{proof}
\emph{Finite-type support.}
By freezing and the component factorization of
\cite[Corollary~2.6]{FL} and \eqref{eq:desired}, it suffices to
consider a finite-type matrix. Its $g$-vector cones cover the
whole space \cite[Theorem~10.6]{Reading}, and the generating
vectors of each cone form an integral basis by tropical duality
\cite[Theorem~1.2]{NZ} and sign coherence \cite{GHKK}. Thus every
degree occurs for a localized cluster monomial. By
\cite[Theorem~2.8]{FL} these monomials exhaust the global cluster
basis. There is an acyclic seed \cite[Theorem~1.6]{FZII}, so the
strongly positive basis of \cite[Theorem~3.1]{Tang3} contains all
these monomials and must coincide with them. This gives positive
structure constants and also Laurent positivity, since multiplying
by a sufficiently large initial monomial clears all negative
mutable exponents. Formula~\eqref{eq:scalarinc} now gives
nonnegative increments.

\smallskip\noindent\emph{Small displacements.}
By Proposition~\ref{prop:freeze}, only
$d=(1,1)$ on a connected pair of vertices needs proof.
After relabeling, write $B_{12}=-b$ and $B_{21}=r$ with
$b,r>0$. Set
$[m]_w=(w^m-w^{-m})/(w-w^{-1})$.
The exchanges at $1,2$ give
$C_{e_1}=1+y_1$ and
$C_{e_2}=1+y_2+[r]_{u^{\kappa_1}}y^{(1,1)}$
up to terms with first displacement at least two.
Indeed, in the second exchange the term containing the $r$th
power of the first exchanged variable contributes the symmetric
quantum binomial coefficients. Multiplying the two injective
monomials with multiplicities $h_1,h_2$ gives
\begin{align*}
 C_h(1,1)&=[h_2]_{u^{\kappa_2}}
 \bigl(u^{-\kappa_1 h_1}[r]_{u^{\kappa_1}}
        +u^{\kappa_1 r}[h_1]_{u^{\kappa_1}}\bigr)\\
 &=[h_2]_{u^{\kappa_2}}[h_1+r]_{u^{\kappa_1}}.
\end{align*}
The two terms arise by taking displacement $(1,1)$ in the second
factor or displacements $e_1,e_2$ in the two factors, respectively.
Choose $f,h$ of disjoint support with $f-h=g$.
Then $A_{(f,h)}(e_i)=0$ by restriction to a single vertex.
Consequently $l_g(1,1)$ is obtained from
$u^{\langle f,d\rangle}C_h(1,1)$ by keeping the nonpositive powers
of $u$ and reflecting the strictly negative ones. All the
coefficients are nonnegative.
\end{proof}

\smallskip\noindent\emph{An obstruction to positive multiplication.}
We extend Tang's counterexample \cite[Theorem~1.3]{Tang} to
each rank-two pair $(b,r)$ for which neither parameter divides
the other.

\begin{thm}\label{thm:chain}
If all structure constants of the global cluster basis are
quantum positive, the symmetrizer entries in each connected
component of $B$ are totally ordered by divisibility.
\end{thm}
\begin{proof}
\emph{An incomparable pair.}
Suppose first that the two vertices are adjacent. By
Proposition~\ref{prop:freeze} we may restrict to this pair.
After relabeling and removing a common factor of the two
symmetrizer entries, write
\[ B=\begin{pmatrix}0&-ks\\ kt&0\end{pmatrix},\qquad D=\operatorname{diag}(s,t),\qquad k\ge1,\quad \gcd(s,t)=1,\quad s,t>1. \]
Indeed $B_{12}t=-B_{21}s$ and $s,t$ are coprime.
The common factor only rescales the exponents of $u$, by
\cite[Corollary~2.6]{FL} and \eqref{eq:desired}.
Set $c=(1,1)$, $g=(kt,-s)$ and $M=st-s-t>0$. We claim that
for every $f-h=g$,
\begin{equation}\label{eq:negative}
 [u^M]A_{(f,h)}(c)=-1.
\end{equation}

Write $f=(kt+x,y)$ and $h=(x,s+y)$ with $x,y\ge0$.
In \eqref{eq:factor} both proper terms at $c$ vanish.
Indeed, $g-e_1B=(kt,(k-1)s)$ and $g-e_2B=(0,-s)$, so the
respective coefficients at $e_2$ and $e_1$ vanish by restriction
to one vertex. The calculation for small displacements gives
\begin{align*}
 l_g(c;v)+A_{(f,h)}(c)
 &=u^{s(kt+x)+ty}[s+y]_{u^t}[kt+x]_{u^s}\\
 &=u^{-M}\Bigl(\sum_{i=0}^{kt+x-1}u^{2si}\Bigr)
          \Bigl(\sum_{j=0}^{s+y-1}u^{2tj}\Bigr).
\end{align*}
The coefficient of $u^{-M}$ on the right is one, whereas
the coefficient of $u^M$ is zero.
Indeed, $si+tj=M$ with $i,j\ge0$ would imply
$s(i+1)+t(j+1)=st$. Coprimality forces $i+1\ge t$ and
$j+1\ge s$, a contradiction. Since $A_{(f,h)}(c)\in u\Z[u]$,
bar invariance of $l_g(c;v)$ gives \eqref{eq:negative}.
Restoring the leading monomial factor
does not change the sign.

\smallskip\noindent\emph{Reduction to adjacent vertices.}
Take a shortest path between two vertices with incomparable
entries. This path has no chord. If its length exceeds one, mutate the
first endpoint if necessary to orient the first two edges as
a directed path. Mutate the first interior vertex and omit it
from the path. The only change among the remaining path vertices
in this second mutation is the creation of the edge joining
its two neighbors. Repeating makes the original endpoints
adjacent. Mutation preserves $D$, and the global cluster basis
is independent of the seed. Thus the rank-two calculation applies.
\end{proof}

The same family gives a negative coefficient in a change of framing.
With the notation of the proof take $f=(kt,0)$ and
$h=(0,(k+1)s)$. The first exchange gives
$[X^{(e_1,0)}I_{e_1}]=1+u^s L_{-E_1}$.
Since $-e_1B$ is nonnegative, \eqref{eq:scalarinc} reduces to
\[ A_{(f+e_1,h+e_1)}(c+e_1)-A_{(f,h)}(c+e_1)=u^{s(1+kt)}A_{(f-e_1B,h)}(c). \]
Here $f-e_1B-h=g$, so \eqref{eq:negative} gives a negative
coefficient in the increment. Even the step-two unimodality
in Theorem~\ref{thm:coeffIntro} can fail. For $s=2$, $t=5$ and
$k=1$, take $(f',h')=((5,0),(0,2))$, so $f'-h'=g$.
The only nonpositive power of $u$ in $l_g(c;v)+A_{(f',h')}(c)$
is $u^{-3}$ with coefficient one. Thus $l_g(c;v)=v^3+v^{-3}$.

\section{Laurent coefficients and quiver Grassmannians}\label{sec:grass}

We return to a skew-symmetric seed admitting a reddening sequence
with $D=I_n$ and take $f=[g]_+$ and $h=[-g]_+$.

\subsection{Quiver Grassmannians for acyclic seeds}
For $Q$ acyclic we have $W=0$, $\mathcal A=\C Q$ and
$X_{h,d}=\operatorname{Gr}_d(\mathcal J_h)$ by Lemma~\ref{lem:finsupport}.
In $(\mathcal J_h)_i=\bigoplus_{p:i\to j}\C^{h_j}$ each arrow projects
to paths starting with it and removes it. The Grassmann bundles
of \S\ref{sec:coeff} give smooth projective connected $X_{h,d}$ when nonempty
\cite[Proposition~3.9 and Theorem~4.10]{Rei}.

For $\alpha\in S=\Hom_Q(\mathcal J_h,\mathcal J_f)$ let
$Z_{\alpha,d}=\operatorname{Gr}_d(\ker\alpha)$. We show below that
these form smooth projective families over a common dense open
$S^\circ\subset S$, allowing empty fibers. Write
$H^i(Z_{\alpha,d})^{\rm mon}$ for the invariants of
$\pi_1(S^\circ,\alpha)$ on rational cohomology. The Chern classes
of the universal subbundles generate the \emph{tautological subalgebra}.

\begin{thm}\label{thm:acyclic}
For $Q$ acyclic and $\alpha\in S^\circ$, every nonempty $Z_{\alpha,d}$
has dimension $n_d=-\chi(d,d)-g\cdot d$, and
\begin{equation}\label{eq:monodromy}
 l_g(d;v)=\sum_i\dim H^i(Z_{\alpha,d})^{\rm mon}\,v^{i-n_d}.
\end{equation}
The invariant cohomology is the tautological subalgebra.
Writing $\mathcal H=H^\bullet(X_{h,d},\Q)$, restriction induces
\[ \mathcal H/\operatorname{Ann}_{\mathcal H}(e_f)\simeq H^\bullet(Z_{\alpha,d},\Q)^{\rm mon}. \]
In particular $[y^d]F_g$ is its total dimension and is positive
exactly when $\ker\alpha$ has a subrepresentation of dimension $d$.
The difference between the bound in Corollary~\ref{cor:rankbound}
and $[v^j]l_g(d;v)$ is the nullity of restriction in degree $n_d-|j|$.
\end{thm}

\begin{proof}
We can assume $X=X_{h,d}$ is nonempty. Since $U_d$ is a point,
$M_{h,d}^i=H^i(X,\Q)$. Restricting $\alpha$ to a subrepresentation
$V\subset\mathcal J_h$ gives a section of $\mathcal E_f^\vee$
on $X$ with zero scheme $Z_{\alpha,d}$. Indeed,
evaluation $S\to\Hom_Q(V,\mathcal J_f)\simeq\bigoplus_i\Hom(V_i,\C^{f_i})$
is surjective by injectivity of $\mathcal J_f$. Thus
$\mathcal Z=\{(V,\alpha)\in X\times S:\alpha|_V=0\}$ is a vector
bundle of rank $\dim S-r$ over $X$, where $r=f\cdot d$.
Its projection to $S$ is projective. If it is dominant, the
general fiber is smooth of dimension $\dim X-r=n_d$ by generic
smoothness. Otherwise a general section is nowhere zero, so $e_f=0$.
The finitely many $d\le\dim\mathcal J_h$ admit a common open $S^\circ$.

Let $\iota:Z_{\alpha,d}\hookrightarrow X$ be the inclusion of a nonempty
smooth fiber in $X$. The global invariant cycle theorem
\cite[Theorem~1.7.1]{dCM} for $\mathcal Z\to S$ gives
\[ \operatorname{im}\bigl(\iota^*:H^i(X,\Q)\to H^i(Z_{\alpha,d},\Q)\bigr) = H^i(Z_{\alpha,d})^{\rm mon} . \]
Indeed $\mathcal Z$ is smooth and the projection induces
$H^i(X,\Q)\simeq H^i(\mathcal Z,\Q)$. The image is tautological
since the Chern classes of the $\mathcal V_i$ generate $H^\bullet(X,\Q)$
by \cite[Theorem~5.2]{Rei}.

The monodromy representations are semisimple by the decomposition
theorem for the smooth projective family over $S^\circ$ \cite{BBD}. Thus the Poincar\'e pairing remains
perfect on the invariant subspaces in degrees $i$ and $2n_d-i$.
Indeed, an invariant class pairs trivially with all nontrivial
irreducible summands. By adjunction the Gysin map $\iota_*$ is injective
on the image of $\iota^*$, since the complementary invariant classes also
come from $X$. Finally,
\[ \iota_*\iota^*=c_r(\mathcal E_f^\vee)\smile-=(-1)^r e_f\smile- . \]
Thus $\ker \iota^*=\operatorname{Ann}_{\mathcal H}(e_f)$, also for an
empty fiber. Theorem~\ref{thm:coeffIntro} gives \eqref{eq:monodromy},
and a nonempty fiber has a nonzero invariant constant class.
For the last assertion take degree $n_d-|j|$ in the restriction map
and use \eqref{eq:outgoing} and bar invariance.
\end{proof}

For dimension vectors $a,b$, write $a\hookrightarrow_Q b$ if a
general representation of dimension $b$ has a subrepresentation of
dimension $a$. By Schofield's criterion
\cite[Theorems~3.3 and~5.4]{Sch}, this is equivalent to
\[ a\le b,\qquad \chi(z,b-a)\ge0\quad\text{for every }z\hookrightarrow_Q a. \]
This gives a finite test. We always include $z=a$ and apply the
criterion recursively only for $z<a$.

\begin{cor}[Graded support]\label{cor:graded-support}
For acyclic $Q$ compute $\beta=\beta(g)$ from sinks to sources by
\[ \beta_i=\Bigl[\sum_{i\to j}\beta_j-g_i\Bigr]_+. \]
Then $\ker\alpha$ is a general representation of dimension $\beta$
for general $\alpha$, and
\[ [v^j]l_g(d;v)>0\quad\Longleftrightarrow\quad d\hookrightarrow_Q\beta,\quad |j|\le n_d,\quad j\equiv n_d\pmod2. \]
If $d\hookrightarrow_Q\beta$, then $n_d=\chi(d,\beta-d)$ and the
coefficients at both extremes are one. For every integer $k\ge1$,
\[ [y^{kd}]F_{kg}>0\quad\Longleftrightarrow\quad [y^d]F_g>0. \]
Moreover, $\beta$ is the greatest exponent of $F_g$ in the
componentwise order and determines all $l_g(d;v)$.
\end{cor}

\begin{proof}
A morphism to $\mathcal J_f$ is specified by independent maps
$(\mathcal J_h)_i\to\C^{f_i}$, one at each vertex. Write $K=\ker\alpha$.
Once the successor spaces are fixed, $K_i$ is the kernel of the
restriction of the $i$th map to
$\C^{h_i}\oplus\bigoplus_{i\to j}K_j$.
This restriction is general, giving the recursion for $\beta$.
With a general choice of basis, the inclusion of $K_i$ is a general
matrix of full column rank. Its projections to the summands $K_j$
are therefore general arrow matrices. Induction from the sinks
proves the assertion about $K$.

For $d\le\beta$ the recursion gives $-g\cdot d=\chi(d,\beta)$.
By Theorem~\ref{thm:acyclic}, nonvanishing is equivalent to
$d\hookrightarrow_Q\beta$. In that case the invariant $H^0$ has
dimension one since $X_{h,d}$ is connected. This gives the coefficient
at $-n_d$. Theorem~\ref{thm:coeffIntro} now gives the entire interval
in steps of two and the other extreme.

By Schofield's inequalities $a\hookrightarrow_Q a+b$ is unchanged
when $b$ is multiplied by $k$. Duality identifies this condition
with $b\hookrightarrow_{Q^{\rm op}}b+a$, so we may also multiply
$a$ by $k$. Apply this to $a=d$, $b=\beta-d$ and use
$\beta(kg)=k\beta(g)$. If $d\not\le\beta$, both coefficients vanish.

Finally $l_g(\beta;v)=1$ and every exponent is at most $\beta$.
On $\operatorname{supp}\beta$ we have
$g_i=\sum_{i\to j}\beta_j-\beta_i$. Restriction to this support
by Proposition~\ref{prop:freeze} therefore determines every
coefficient.
\end{proof}

In particular, on a fixed acyclic quiver two ordinary $F$-polynomials
coincide if and only if their greatest exponents agree. In this case
their graded coefficients agree as well.

\begin{ex}\label{ex:lines}
Consider the two-arrow Kronecker quiver with the indicated degree
and displacement.
\[
\begin{tikzpicture}[quiver]
  \node[vertex] (1) at (0,0) {$1$};
  \node[vertex] (2) at (1.90,0) {$2$};
  \draw[qarrow] (1) to[bend left=17] (2);
  \draw[qarrow] (1) to[bend right=17] (2);
\end{tikzpicture}
\qquad g=(2,-2),\qquad d=(1,1).
\]
At vertex $1$ the kernel of a general
$\alpha$ is a general plane in $\C^2\oplus\C^2$. The two projections
of this plane to $\C^2$ are isomorphisms. A subrepresentation of
dimension $(1,1)$ amounts to an eigenline of the composite of
one projection with the inverse of the other. The two distinct eigenlines give two points, but the
image from the connected $X_{h,d}$ consists of the constants. Thus
$[y_1y_2]F_g=1$, whereas the Euler characteristic of this quiver
Grassmannian is $2$. Compare \cite[Example~6.15]{Nak}.
\end{ex}

\subsection{An obstruction to using a single representation}
For a finite-dimensional complex representation $V$ write
$F_V(y)=\sum_d\chi_{\rm top}(\operatorname{Gr}_d(V))y^d$ as in
\cite[(1.6)]{DWZII}. Lemma~\ref{lem:pathfinite} gives
$F_{-h}=F_{\mathcal J_h}$. For mixed signs, Example~\ref{ex:lines}
rules out a general kernel. For the next quiver even a special choice of $V$ cannot give $F_g$.

\begin{prop}\label{prop:no-module}
For the following quiver and degree, no representation $V$
satisfies $F_V=F_g$. We order the vertices as $s_1,s_2,t_1,\ldots,t_5$.
\[
\begin{tikzpicture}[quiver]
  \node[vertex] (s1) at (0,1.18) {$s_1$};
  \node[vertex] (s2) at (0,-1.18) {$s_2$};
  \foreach \j in {1,...,5}{
    \node[vertex] (t\j) at ({1.22*(\j-3)},0) {$t_{\j}$};
    \draw[qarrow] (s1) -- (t\j);
    \draw[qarrow] (s2) -- (t\j);
  }
\end{tikzpicture}
\qquad g=(8,8,-2,-2,-2,-2,-2).
\]
\end{prop}

\begin{proof}
Here $\beta=(2,2,2,2,2,2,2)$. By Corollary~\ref{cor:graded-support}
the general kernel has general invertible maps $A_j,B_j$ from
$s_1,s_2$ to $t_j$. If $F_V=F_g$, then $\dim V=\beta$ since
$\dim V$ is the greatest exponent of $F_V$.
All arrows of $V$ are invertible. To see this, take dimension one
at one source, zero at the other and full dimensions at all sinks
except $t_j$, where we take zero. The coefficient vanishes for $F_g$,
whereas for $F_V$ it is the dimension of the kernel of the chosen
arrow, by projectivization.

For either representation write $T_j=\mathbb P(B_j^{-1}A_j)$
using its own arrow maps. Take lines at both sources and at the
sinks indexed by $J$, with full spaces elsewhere. For $J\ne\varnothing$
the Grassmannian identifies with the locus where the $T_j$ for
$j\in J$ agree. For the general kernel two maps agree at the two
fixed points of $T_i^{-1}T_j$, and no three agree anywhere.
The invariant cohomology of the two points consists of constants
by connectedness of $X_{h,d}$ and Theorem~\ref{thm:acyclic}.
Thus the coefficients for pairs and triples are $1$ and $0$.

For $V$ each pair must therefore agree at exactly one point,
since two points and a projective line both have Euler characteristic
two. No three agree since their common locus lies in a singleton
and has Euler characteristic zero.

Identify the two projective lines by $T_1$. For $j=2,\ldots,5$, the
map $T_j$ has a unique fixed point, so it has a lift $1+N_j$ to
$\mathrm{SL}_2(\C)$ with $N_j$ a nonzero nilpotent. Their kernel
lines are pairwise distinct by the triple condition. For $i\ne j$
in this range the unique fixed point of $T_i^{-1}T_j$ implies
\[ \operatorname{tr}\bigl((1-N_i)(1+N_j)\bigr) =2-\operatorname{tr}(N_iN_j)\in\{2,-2\}. \]
In a basis along their two kernel lines the nilpotents have nonzero
entries in opposite off-diagonal positions, so $\operatorname{tr}(N_iN_j)$
is nonzero. It must be $4$. Thus the trace pairing on the four
nilpotents has Gram matrix with zero diagonal and all other entries
$4$. Its eigenvalues are $12,-4,-4,-4$. This is impossible for four
elements of the three-dimensional space $\mathfrak{sl}_2(\C)$.
\end{proof}

\subsection{Kernels over Jacobian algebras}\label{sec:jacobian}

We now allow oriented cycles. Let $W$ be a Jacobi-finite
algebraic potential with $L_{p,t}^W=L_p$ for all $p$, as in
Proposition~\ref{prop:recover}. Write $\mathcal A$ for its
completed Jacobian algebra.
One may also choose $W$ nondegenerate. Indeed, a nondegenerate potential
in the completed path algebra exists by \cite[Corollary~7.4]{DWZ}
and is Jacobi-finite by \cite[Corollary~5.2]{Kel}. A sufficiently
long truncation preserves the Jacobian ideal and the right
equivalence class \cite[Proposition~3.14 and Theorem~3.16]{HZ}.
Thus the conclusions about modules over $\mathcal A$ apply to
the original potential as well.

For an $\mathcal A$-module $V$ we have the natural identification
\begin{equation}\label{eq:jac-hom}
 \Hom_{\mathcal A}(V,\mathcal J_h)\simeq\bigoplus_i\Hom_{\C}(V_i,\C^{h_i}).
\end{equation}
For $\alpha\in S=\Hom_{\mathcal A}(\mathcal J_h,\mathcal J_f)$, write
\[ Y=\operatorname{Gr}_d(\mathcal J_h),\qquad Z_{\alpha,d}=\operatorname{Gr}_d(\ker\alpha),\qquad j:Z_{\alpha,d}\hookrightarrow Y. \]

Set $X=X_{h,d}$, $\Delta=h\cdot d-\chi(d,d)$ and $\Phi=w_d\circ\pi_h$.
By Lemma~\ref{lem:finsupport}, $Y$ is open and closed in the
critical scheme of $\Phi$ and is its part over $0_d$. Hence
$\cF=\cF_{h,d}=(\cyc_\Phi\Q_X[\Delta])|_Y$ is a self-dual perverse sheaf.
Writing $\mathbb H$ for hypercohomology, we obtain by proper base
change \cite[Propositions~4.16 and~4.19]{Dimca}
\begin{equation}\label{eq:jac-morse}
 M_{h,d}^i\simeq\mathbb H^{i-\Delta}(Y,\cF).
\end{equation}
This identification respects cup product by classes on $X$.

\smallskip\noindent\emph{A fixed morphism.}
Restricting $\alpha$ to the universal submodule on $Y$ gives, by
\eqref{eq:jac-hom} with $f$ in place of $h$, a section $s_\alpha$
of $\mathcal E_f^\vee|_Y$ with zero locus $Z_{\alpha,d}$. Pulling
back the Thom class along $s_\alpha$ gives the \emph{localized Euler
class}
$\eta_\alpha\in H^{2r}_{Z_{\alpha,d}}(Y,\Q)$, where $r=f\cdot d$.
After forgetting supports its image is
$c_r(\mathcal E_f^\vee|_Y)=(-1)^r e_f|_Y$.

Write $Z=Z_{\alpha,d}$. By adjunction,
$\eta_\alpha$ is a morphism $j_*\Q_Z\to\Q_Y[2r]$. Tensoring with
$\cF$ and applying the projection formula gives a morphism
$j_*j^*\cF\to\cF[2r]$. We write $G_k$ for the induced
\emph{localized Gysin map} and $R_k$ for restriction in the sequence
\[ \mathbb H^{k-r}(Y,\cF)\xrightarrow{\ R_k\ }\mathbb H^{k-r}(Z,j^*\cF)\xrightarrow{\ G_k\ }\mathbb H^{k+r}(Y,\cF). \]

\smallskip\noindent\emph{The family of morphisms.}
Let $\ell=\dim S$. Consider the incidence scheme and its two
projections
\[ \mathcal Z=\{(V,\alpha)\in Y\times S:\alpha|_V=0\},\qquad q:\mathcal Z\longrightarrow Y,\quad p:\mathcal Z\longrightarrow S. \]
As in the acyclic case $p$ is projective and $q$ is the kernel of
the surjection $Y\times S\to\mathcal E_f^\vee|_Y$ given by evaluation.
Set $K=p_*q^*\cF[\ell-r]$.

\begin{thm}\label{thm:jacobian}
For every $\alpha\in S$ we have
\begin{equation}\label{eq:jac-quotient}
 \mathcal B_{g,d}^k\simeq
 \frac{\operatorname{im}R_k}{\operatorname{im}R_k\cap\ker G_k},
 \qquad [v^k]l_g(d;v)=\operatorname{rank}(G_k R_k).
\end{equation}
Equivalently, $[v^k]l_g(d;v)$ is the largest $m$ for which
$\Q_S[\ell-k]^{\oplus m}$ is a direct summand of $K$ in the
constructible derived category. The ordinary coefficient
$[y^d]F_g$ is the sum of these multiplicities over all $k$.
\end{thm}

\begin{proof}
Forgetting supports in $\eta_\alpha$ and tensoring with $\cF$
identifies $G_kR_k$ with cup product by $(-1)^r e_f|_Y$.
Since $n_d=\Delta-r$, its image is $\mathcal B_{g,d}^k$ by
\eqref{eq:jac-morse}. Applying $G_k$ to $\operatorname{im}R_k$
and using Theorem~\ref{thm:coeffIntro} gives \eqref{eq:jac-quotient}.

Assume $Y\ne\varnothing$ and set $A_S=\Q_S[\ell]$. The multiplicity
of $A_S$ in $K[k]$ is the rank of the composition pairing
\[ \Hom(A_S,K[k])\times\Hom(K[k],A_S)\longrightarrow\operatorname{End}(A_S)=\Q . \]
Indeed, maps giving an identity matrix of size $m$ are precisely
a section and a retraction for $A_S^{\oplus m}$.

The first space in the pairing is
$\mathbb H^{k-\ell}(S,K)=\mathbb H^{k-r}(Y,\cF)$ since $q$ is a
vector bundle. By Verdier duality the second is the dual of
$\mathbb H_c^{k+\ell}(S,K)$, since the dualizing complex of $S$
is $\Q_S[2\ell]$. Properness of $p$ and the Thom isomorphism for
$q$ give
\[ \mathbb H_c^{k+\ell}(S,K)=\mathbb H_c^{k+2\ell-r}(\mathcal Z,q^*\cF) \simeq\mathbb H^{k+r}(Y,\cF). \]
Here $Y$ is projective. Let $\gamma\in H_c^{2\ell}(S,\Q)$ have
integral one. Evaluating the composite on $\gamma$ shows that
the pairing is evaluation after cup product by $\gamma$ from
ordinary to compactly supported hypercohomology on $S$.
On $\mathcal Z$ this is cup product by $p^*\gamma$, the restriction
of the Thom class of $Y\times S$ to the subbundle $\mathcal Z$.
By multiplicativity of Thom classes it corresponds under the Thom
isomorphism for $q$ to the Euler class of the quotient bundle
$\mathcal E_f^\vee|_Y$. Thus the rank is again the rank of
$G_kR_k$, as required.
\end{proof}

On a connected dense open subset of $S$ where the cohomology sheaves
of $K$ are locally constant, each such summand gives a monodromy
invariant in $\mathbb H^{k-r}(Z,j^*\cF)$. For acyclic $Q$, we have
$Y=X$ and $\cF=\Q_X[\Delta]$. For general $\alpha$ the section is
transverse and $G_k$ is the usual Gysin map. By
Theorem~\ref{thm:acyclic} all the invariants then come from these
summands. The next example shows why the splitting over all of $S$
matters when $Q$ has cycles.

\begin{ex}[Three points with trivial monodromy]\label{ex:jacobian}
Even with trivial monodromy the restriction map in
\eqref{eq:jac-quotient} can fail to be surjective. Adjoin a source $0$
to the oriented triangle and order the vertices as $0,1,2,3$.
\[
\begin{tikzpicture}[quiver,scale=.89]
  \qtriangle
  \qcycle
  \node[vertex] (0) at (0,0) {$0$};
  \foreach \i in {1,2,3} \draw[qarrow] (0) -- (\i);
\end{tikzpicture}
\qquad g=(3,-1,-1,-1),\qquad d=(1,1,1,1).
\]
For the triangle potential and general $\alpha$, we have
\[ l_g(d;v)=2,\qquad \dim H^\bullet(Z_{\alpha,d})^{\rm mon}=3,\qquad \dim H^\bullet_{\rm taut}(Z_{\alpha,d})=1, \]
where the last term denotes the dimension of the tautological
subalgebra. We take monodromy over the dense open in $S$ specified below.

The sequence $(0,1,2,3,1)$ is reddening. By \eqref{eq:c} the
successive $c$-vectors are $e_0,e_1,e_2,e_1+e_3,e_3$, with
final vectors $-e_0,-e_3,-e_2,-e_1$. For $h=(0,1,1,1)$ the
squarefree rule of \S\ref{sec:signed} gives $C_h(d)=2[2][3]$.
Indeed, the two choices $e_3,e_2,e_1,e_0$ and $e_1+e_3,e_2,e_0$
give factors $1,[2],1,[3]$ and $[2],1,[3]$, respectively.

We have $s_d=-\infty$ in Corollary~\ref{cor:rankbound}. Indeed,
take $a+b=d$ with $a,b\ne0$. If $a$ is supported on the triangle
or at $0$ alone, one factor restricts to the unit, so
$A_{\framing}(a)=0$ by Proposition~\ref{prop:freeze}. Otherwise
$b$ is supported on an arrow or a vertex, where $g-aB$ restricts
to $(1,-1)$ in arrow order or to zero, respectively. In either
case $-\chi(b,b)-(g-aB)\cdot b=-1$, so Theorem~\ref{thm:acyclic} and restriction give
$l_{g-aB}(b)=0$. Since $r=3=\deg_v C_h(d)$, equality in
Corollary~\ref{cor:rankbound} gives $l_g(d;v)=[v^3]C_h(d)=2$.

We next compute $Z_{\alpha,d}$. As in Example~\ref{ex:triangle}, the
triangle potential is nondegenerate and the three paths of length
two along the triangle generate the Jacobian ideal. Every potential
with nonzero cubic coefficient gives the same completed Jacobian
algebra, since higher powers of the triangle only multiply each
nonzero cyclic derivative by a unit.

At cycle vertex $i$, write $(\mathcal J_h)_i=\C s_i\oplus\C t_i$
using the duals of the trivial path and the arrow $i\to i+1$.
The arrow kills $s_i$ and sends $t_i$ to $s_{i+1}$. At vertex $0$
the space is the direct sum of the three cycle spaces, with the
three projections as arrow maps. Since $\mathcal J_f$ is supported
at $0$, the map $\alpha$ is given by an arbitrary map from this
six-dimensional space to $\C^3$.

Write $V_s=\bigoplus_i\C s_i$ and $V_t=\bigoplus_i\C t_i$. On the
dense open where $\alpha|_{V_s}$ is invertible, the kernel at $0$
is the graph of a map $P:V_t\to V_s$. Of the three cycle lines
$L_i$ of a subrepresentation at most one can differ from $\C s_i$,
since such a line forces the next line to be $\C s_{i+1}$. There
must be one exception since the graph meets $V_s$ only at zero.
Write $Pt_i=\sum_j P_{ji}s_j$. The exceptional index $i$ determines
all the lines by
\[ L_0=\C(t_i+Pt_i),\qquad L_i=\C(t_i+P_{ii}s_i),\qquad L_j=\C s_j\quad(j\ne i,\ j\ne0). \]
Each choice works. These three algebraic sections exhaust the
reduced family over this open. Thus monodromy fixes all of
$H^0(Z_{\alpha,d},\Q)=\Q^3$, and the tautological subalgebra
consists of the constants.

Take $W$ equal to the triangle. Here $\Delta=5$ and
$r=3$. We may shrink the open set by requiring
$P_{ii}\ne0$ for each $i$. At all three points the
outgoing framing maps on the cycle are nonzero. Setting them equal
to one gives coordinates on $X$ consisting of the cycle arrow
scalars $x_1,x_2,x_3$ and the projective class of the three maps
from the source. At the point labeled $i$, only $x_i$ is nonzero
among the cycle arrows. On $x_i\ne0$ we may replace
$x_{i+1}$ by $x_i x_{i+1}$. In these coordinates $\Phi$ is the
product of two coordinates transverse to $Y$ along the entire
section. The transverse Milnor fiber retracts onto a circle.
Thus $\cF_{h,d}$ restricts along each section to a constant
rank-one local system in degree $2-\Delta=-3$. Even with these
coefficients all three classes are monodromy invariant.

By \eqref{eq:jac-morse} and \eqref{eq:outgoing}, the dimension of
$\mathbb H^{-3}(Y,\cF_{h,d})$ is the coefficient of $v^{-3}$ in
$C_h(d)$, namely two. Since $G_0R_0$ has rank two, the restriction
image is a plane in $\Q^3$, and $G_0$ is injective on this plane.
Thus only two of the three constant summands on the open set
split off over $S$.
\end{ex}

\subsection{Nonemptiness and the support of the ordinary polynomial}

\begin{cor}\label{cor:jac-support}
For every $W$ as in \S\ref{sec:jacobian} and every morphism
$\alpha:\mathcal J_h\to\mathcal J_f$ over $\mathcal A$,
\[ [y^d]F_g\ne0\quad\Longrightarrow\quad\operatorname{Gr}_d(\ker\alpha)\ne\varnothing. \]
\end{cor}

\begin{proof}
If $Z_{\alpha,d}$ is empty, then every $G_kR_k$ in
\eqref{eq:jac-quotient} factors through zero.
\end{proof}

\begin{cor}\label{cor:acyclic-support}
Suppose $Q_I$ is acyclic for $I=\operatorname{supp}d$.
The graded support criterion and the scaling equivalence of
Corollary~\ref{cor:graded-support} hold at $d$ with $Q_I$, $g|_I$
and $d|_I$ in place of $Q,g,d$. In particular we compute $\beta$
on $Q_I$. For any Jacobi-finite algebraic potential, the monodromy
formula \eqref{eq:monodromy} and the identification of the invariants
with the tautological subalgebra hold at $d$ for a general morphism
of injectives over the completed Jacobian algebra.
\end{cor}

\begin{proof}
By Proposition~\ref{prop:freeze}, $l_g(d)$ is the coefficient
for $Q_I$ with degree $g|_I$ and displacement $d|_I$. The same
holds for $kg,kd$ with $k\ge1$, proving the numerical assertions.
Killing the vertex idempotents outside
$I$ in $\mathcal A$ gives the path algebra of $Q_I$. Indeed, a
surviving cyclic derivative would come from a cycle entirely in $I$.

By \eqref{eq:jac-hom}, the largest submodule of $\mathcal J_h$
supported on $I$ is the injective for $Q_I$ with multiplicities
$h|_I$, and similarly for $f$. Every map between these submodules
extends to a map $\mathcal J_h\to\mathcal J_f$ by injectivity of
$\mathcal J_f$. The resulting map on parameter spaces is a
surjective linear map. All submodules of dimension $d$ are supported
on $I$, so the family of Grassmannians is the pullback of the
acyclic family along this map. Choosing a linear splitting adds
only an affine space factor to the parameter space and preserves
monodromy and the tautological classes.
\end{proof}

\subsection{A vanishing coefficient for a nonempty Grassmannian}

The converse of Corollary~\ref{cor:jac-support} can fail even
when the Grassmannian consists of a single reduced point.

Take vertices $a_i,b_i$ for $i\in\Z/3\Z$, represented by $1,2,3$. The solid arrows
are $x_{ij}:a_i\to b_j$ for $i\ne j$, and the dashed arrows
are $z_i:b_i\to a_i$. List the $a_i$ first.
\[
\begin{tikzpicture}[quiver]
  \node[vertex] (b3) at (-1.90,1.14) {$b_3$};
  \node[vertex] (a3) at (-1.90,-1.14) {$a_3$};
  \node[vertex] (a1) at (-.1,.47) {$a_1$};
  \node[vertex] (b2) at (-.1,-.47) {$b_2$};
  \node[vertex] (a2) at (1.90,1.14) {$a_2$};
  \node[vertex] (b1) at (1.90,-1.14) {$b_1$};
  \foreach \i/\j in {1/2,1/3,2/1,2/3,3/1,3/2}
    \draw[->] (a\i) -- (b\j);
  \draw[->,densely dashed] (b3) -- node[arrowlabel,left] {$z_3$} (a3);
  \draw[->,densely dashed] (b1) -- node[arrowlabel,pos=.29,below left=-1pt] {$z_1$} (a1);
  \draw[->,densely dashed,preaction={draw=white,line width=2pt,-}]
    (b2) -- node[arrowlabel,pos=.71,above left=-1pt] {$z_2$} (a2);
\end{tikzpicture}
\qquad
\begin{aligned}
 f&=k\sum_i e_{a_i},\qquad h=k\sum_i e_{b_i},\qquad k\ge1,\\
 g&=(k,k,k,-k,-k,-k),\\
 d&=(1,1,1,1,1,1).
\end{aligned}
\]

Write $\omega_{ij}=\omega_{ji}$ for the coefficient in $W$ of
the cyclic word $x_{ji}z_j x_{ij}z_i$, composing from right to left.
These three words are all the cycles of length four up to rotation.

\begin{thm}\label{thm:missing}
This quiver admits a reddening sequence. Its nondegenerate
potentials are precisely those with
$\omega_{12}\omega_{23}\omega_{31}\ne0$.
For every such potential and a general morphism
$\alpha:\mathcal J_h\to\mathcal J_f$, the scheme
$\operatorname{Gr}_d(\ker\alpha)$ consists of $k$ reduced points,
yet $l_g(d;v)=0$. In particular, for $k=1$ the submodule is
unique. The conclusion holds for a general polynomial potential
of degree at most $m$ for every $m\ge4$.
\end{thm}

\begin{proof}
Let $\mu_a$ and $\mu_b$ denote mutation at all three vertices
of the indicated type. The mutations within each triple commute.
Either operation reverses all arrows, since the new arrows cancel
in pairs. Along $\mu_a,\mu_b,\mu_a$ the vectors at the mutation
sites in \eqref{eq:c} are successively
$e_{a_i},e_{a_i}+e_{b_i},e_{b_i}$. The final vectors at $a_i,b_i$
are $-e_{b_i},-e_{a_i}$, respectively.

\smallskip\noindent\emph{The potential.}
Mutating at $a_i$ and $a_j$ creates one arrow each way between
$b_i$ and $b_j$. The coefficient pairing them is $\omega_{ij}$,
since only the indicated four-cycle contracts to their product.
Admissibility forces this coefficient to be nonzero
\cite[\S\S4--5]{DWZ}.

Conversely, assume all three coefficients are nonzero.
In the completed Jacobian algebra, $\partial_{x_{ji}}W=0$ gives
$z_j x_{ij}z_i\in\mathfrak m^5$. Every path of length four
contains such a subpath. Hence $\mathfrak m^4\subseteq\mathfrak m^6$,
so $\mathfrak m^4=0$ by separatedness. All cycles vanish, proving
rigidity and thus nondegeneracy \cite[Corollary~8.2]{DWZ}.
Only the quartic terms contribute to the relations, which read
\[ z_j x_{ij}z_i=0\quad(i\ne j),\qquad \sum_{j\ne i}\omega_{ij}x_{ji}z_j x_{ij}=0\quad(i=1,2,3). \]

\smallskip\noindent\emph{The global cluster basis coefficient.}
Set $H=\sum_i e_{b_i}$. We compute the coefficient at $d$
in $I_{kH}$ by the squarefree rule of \S\ref{sec:signed}.
Apply the three groups of mutations in reverse order. If we
choose $e_{a_i}+e_{b_i}$ for $i$ in a subset $J$ of size $j$,
then in the first and last groups we must choose $e_{b_i}$ and
$e_{a_i}$, respectively, for $i\notin J$. The first choices
contribute $[k]$ each. Each middle choice contributes $[k+3-j]$,
since $B_{b_t a_i}=1$ for every $t\notin J$ and $i\in J$.
At the last group all three $b$-coordinates have appeared, and
$\sum_t B_{b_t a_i}=1$, so each remaining factor is one.
The vectors in each group pair to zero with one another. Thus
\[ C_{kH}(d)=\sum_{j=0}^3\binom{3}{j}[k]^{3-j}[k+3-j]^j. \]
The $j$th summand has $v$-degree $3(k-1)+j(3-j)\le3k-1$.
Thus $\deg_v C_{kH}(d)<3k=f\cdot d$, so
Corollary~\ref{cor:rankbound} gives $l_g(d;v)=0$.

\smallskip\noindent\emph{The submodules.}
In $\mathcal J_h$ let $S_i=\ker z_i$ at $b_i$, the copy of
$\C^k$ for the trivial path. At $a_i$ the vectors mapping into
$S_{i-1}$ and $S_{i+1}$ form $T_i=S_{i-1}\oplus S_{i+1}$,
with the two projections as arrow maps. Indeed, these vectors
are the functionals on paths of length one, which are independent
since the Jacobian ideal lies in $\mathfrak m^3$.
By \eqref{eq:jac-hom}, a general $\alpha$ corresponds to independent
general maps $\beta_i:(\mathcal J_h)_{a_i}\to\C^k$. Thus the
$U_i=T_i\cap\ker\beta_i$ are graphs of independent general
isomorphisms $P_i:S_{i-1}\to S_{i+1}$.

A submodule of dimension $d$ in $\ker\alpha$ has one line at
each vertex. If all $z_i$ vanish on it, the lines at $b_i$ lie
in $S_i$ and those at $a_i$ in $U_i$. Each $P_i$ must identify
the two neighboring lines, which then determine the line at $a_i$.
Conversely these conditions suffice by \eqref{eq:jac-hom}.
We obtain the scheme of eigenlines of $P_3P_1P_2$ on $S_1$.
This general element of $\GL_k$ has $k$ distinct eigenvalues,
so the scheme consists of $k$ reduced points.

To prove that all $z_i$ vanish, choose bases of the lines and
use the arrow names for their scalars. If $z_i\ne0$, the first
relations force both arrows out of $a_i$ to map its line into
the neighboring socles. The line lies in $U_i$, so both
projections are nonzero. Hence $z_j=0$ for $j\ne i$.
For such a $j$ the second relation at $j$ gives
$\omega_{ij}x_{ij}z_i x_{ji}=0$, so $x_{ji}=0$.
Both arrows out of $a_j$ now take its line into socles.
This contradicts injectivity of both projections on $U_j$.

At every point all $x_{ij}$ are therefore nonzero.
In local bases the second set of relations is a linear system
in the $z_i$ with symmetric matrix, zero diagonal and entries
$\omega_{ij}x_{ij}x_{ji}$ off the diagonal. Its determinant is
twice the product of the entries above the diagonal, a unit.
Thus the $z_i$ vanish scheme-theoretically. The condition on
the three coefficients defines a nonempty open set in every
degree bound $m\ge4$.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT 6.3 Astra and Codex to explore and review proofs, revise the exposition and check examples.
The author takes full responsibility for the mathematical content.

\makeatletter
\renewcommand{\@biblabel}[1]{[#1]}
\makeatother

\end{document}